%% file: Origin_of_Life_Monograph.tex
\documentclass[11pt]{article}
\input{preamble}

\newcommand{\ProofRepository}{\url{https://github.com/lixiviant-ai/palomar-from-chemical-heredity-to-genetic-templates}}
\newcommand{\RepoCommit}{\href{https://github.com/lixiviant-ai/palomar-from-chemical-heredity-to-genetic-templates/commit/3c26f98669f0cadae319bafcaed15849d299be16}{\texttt{3c26f98669f0cadae319bafcaed15849d299be16}}}

\title{\bfseries From Chemical Heredity to Genetic Templates}
\author{}
\hypersetup{pdftitle={From Chemical Heredity to Genetic Templates},pdfauthor={}}
\date{December 5, 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent
A chemical compartment can hold many stable compositions and still fail to pass any one of them to
its offspring. We study this gap in a reversible stochastic reaction network with $k$ binary
slots, a maintained fuel bath and a division rule that depends on the molecule counts themselves.
Four questions that are often merged turn out to have four different answers.
\emph{Storage} is limited by concentration: because the reverse of pair annihilation feeds both
members of a slot equally, a contrast $\rho$ survives only above a threshold concentration $\prho$,
so one shared volume must hold total concentration $k\prho$. \emph{Emergence} needs no prepared
founder: a symmetric compartment acquires a uniformly distributed word within $O(\log M)$
divisions, where $M$ is the copy number per slot. \emph{Inheritance} by both daughters over $T$
divisions with error $\delta$ costs $\Theta(\log(kT/\delta))$ copies per slot in a shared volume;
in separate phases of fixed density it costs $\Theta(T)$ copies and erases the founder's
identity, unless reaction rates grow sublinearly with phase size, which restores the logarithm
and, with bulk exchange, imposes a maximal droplet size. \emph{Competition} depends on age and on
throughput: a faster newcomer facing a resident of random age wins more often than not exactly
when the ratio of their division periods is below a critical value of approximately $0.6355$,
and a digital template sharing a
conserved monomer stock can gain an advantage only if it incorporates more than one genome
length per compositional doubling. The exact algebraic, combinatorial and series identities behind
these results are verified in the Lean~4 proof assistant; the stochastic limit arguments are
proved in the technical appendix.
\end{abstract}

\section{Four questions about prebiotic heredity}\label{sec:intro}

In 1971 Eigen showed that a replicating polymer can keep its sequence only if copying is accurate
enough for the best sequence to outgrow its own mutants \cite{eigen}. The result posed a
difficulty that has shaped the field since: accurate copying seems to need long catalysts, and long
catalysts need accurate copying. One proposed escape stores information without sequences.
Kauffman and Dyson argued that a sufficiently diverse set of mutually catalytic molecules could
maintain itself collectively \cite{kauffman,dyson}, and Segr\'e, Ben-Eli and Lancet made the
hereditary claim explicit: the \emph{composition} of an assembly, the relative amounts of its
constituents, might be passed from a growing assembly to its fragments
\cite{segre}. Vasas, Szathm\'ary and Santos then tested a model of this kind and found that it
did not respond to selection as a genetic system does \cite{vasas}. Meanwhile, work on active
droplets showed that a chemically driven phase can grow and divide by purely physical means
\cite{zwicker}, which makes the question concrete again. If compartments divide without any
machinery, what can their chemistry remember?

This paper answers that question for a model small enough to analyse completely and large enough
to carry an arbitrary amount of information. The model is a reversible reaction network with $k$
two-state slots, so that a compartment can in principle store any word of $k$ signs. It is coupled
to a fuel bath through a thermodynamically consistent drive, it grows by its own reactions, and it
divides when its molecule count reaches a threshold, each molecule choosing a daughter by a fair
coin. Nothing is copied. Whatever is inherited is inherited because the chemistry of each daughter
returns to the composition of the parent. We call heredity of this kind \emph{compositional}, and
heredity by a sequence copied position by position \emph{digital}; the last of our questions is
when the second can displace the first.

The central point of the paper is that ``heredity'' in such a system is four separate properties,
each with its own budget.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item \emph{Storage.} Does the network have $2^k$ stable compositions inside one compartment?
\item \emph{Emergence.} Does a compartment that begins with no identity acquire one?
\item \emph{Inheritance.} Do both daughters of a division keep the parent's word, again and again?
\item \emph{Competition.} Does a lineage with a better word, or with a different hereditary
architecture, replace its neighbours?
\end{enumerate}
A system may pass any of these tests and fail the next. Storage is a question about a differential
equation and is settled by concentration. Emergence is a question about noise at an unstable
point. Inheritance is a question about a random walk across many divisions and is settled by copy
number, in a way that depends sharply on how volume is supplied. Competition is a question about
a population and depends on the ages of the competitors and, for templates, on their rate of
material uptake. Table~\ref{tab:summary} lists the answers, and Figure~\ref{fig:architecture}
shows the network and the regimes it passes through.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{.22\linewidth}>{\raggedright}p{.22\linewidth}>{\raggedright}p{.34\linewidth}p{.12\linewidth}@{}}
\toprule
Question and setting & What must be supplied & Result & Where\\
\midrule
Storage, one shared volume & Total concentration $D\ge k\prho$ & All $2^k$ words stationary at
contrast $\rho$; below capacity, washout in bounded time & Theorem~1\\[3pt]
Storage, separate volumes & Mean concentration $\prho$ & Same words, at a cost independent of $k$
& Theorem~1\\[3pt]
Emergence, symmetric founder & $a>0$, $\lambda>0$ & A uniformly distributed word within
$O(\log M)$ divisions & Theorem~2\\[3pt]
Inheritance, shared volume & $D=kp$, $a>0$, $\lambda>0$ & $\Theta(\log(kT/\delta))$ copies per
slot; no exponential reliability on the boundary & Theorem~2\\[3pt]
Inheritance, local phases, volume-proportional rates & Density $p$ only & $\Theta(T)$ copies per
slot; founder information lost & Theorem~3\\[3pt]
Inheritance, local phases, interfacial rates $n_i^{-\theta}$ & Density $p$, $0<\theta\le1$ &
$\Theta(\log(kT/\delta))$ copies; doubling time $\sim M^{\theta}$; size ceiling under bulk
exchange & Theorem~3\\[3pt]
Competition among words & Rate perturbation $e_i$ & Growth gain at least $c_ie_i/2$ per
favourable flip; invasion against a random-age resident iff $\per<\perstar=0.6355\ldots$ &
Theorem~4\\[3pt]
Competition with templates & Shared monomer stock & Fixation $1-\E(1-q/2)^{\Natt}$; long templates
gain only if $\nu>1$ & Theorem~5\\
\bottomrule
\end{tabular}
\caption{The four questions and their answers. Here $k$ is the number of slots, $M$ the newborn
copy number per slot, $T$ the number of inspected divisions, $\delta$ the permitted failure
probability, $\rho$ the required contrast, $a$ and $\lambda$ the polarization and growth rates
defined in Section~\ref{sec:shared}, $\per$ the ratio of division periods and $\nu$ the template
throughput in genome lengths per compositional doubling.}
\label{tab:summary}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig1_architecture.pdf}
\caption{The model and its regimes. \textbf{A}, one of $k$ slots with its two residents, the
maintained fuel and waste baths and the four reversible reactions; coefficients are relative to the
fuel reactions. \textbf{B}, the regimes analysed in Sections~\ref{sec:clock}--\ref{sec:takeover}
with the cost of heredity in each.}
\label{fig:architecture}
\end{figure}

Three features of the analysis deserve mention at the outset. First, the division time is not
imposed. A compartment divides when its own count crosses a threshold, so the inheritance event is
a first passage of the chemical process, and treating it as an independent coin toss would change
the answers. Second, every success criterion inspects \emph{both} daughters. A lineage that keeps
its word in one surviving daughter while the other loses it would be scored as selection, and we
want to separate inheritance from selection, not to assume one in proving the other. Third, each
positive result is paired with a matching limitation: a lower bound, a boundary on which the
result fails, or a counterexample showing that a weaker measurement cannot certify it.

The paper is organized by the four questions. Section~\ref{sec:clock} defines the network and
proves the concentration capacity. Section~\ref{sec:shared} treats emergence and inheritance in a
shared volume, Section~\ref{sec:local} the phases of bounded density, Section~\ref{sec:selection}
competition among words and Section~\ref{sec:takeover} competition with a template.
Section~\ref{sec:scales} translates the results into laboratory units, and
Section~\ref{sec:verification} states exactly which steps are machine-checked. Proofs that require
stochastic limit theory are given in Appendices~A to~F; Appendix~G maps every formal declaration to
its place in the argument.

\section{The reversible clock and the concentration a word requires}\label{sec:clock}

\subsection{The network}
Each slot $i=1,\dots,k$ has two resident species, $X_i$ and $Y_i$. All slots share a fuel $F$ and
a waste $W$ held at fixed activities by an external bath. The reactions are
\begin{equation}\label{eq:network}
 F+X_i\rightleftharpoons 2X_i,\qquad F+Y_i\rightleftharpoons 2Y_i,\qquad
 X_i+Y_i\rightleftharpoons 2W,\qquad X_i\rightleftharpoons Y_i .
\end{equation}
Each resident catalyses its own formation from fuel; the two residents of a slot annihilate one
another into waste; and a slow mirror exchange converts one into the other. If every species is
assigned unit mass, every reaction conserves mass. The two fuel reactions have a common rate
coefficient, which sets the unit of time. Pair annihilation has relative coefficient $h>1$ and
mirror exchange has relative coefficient $\ell>0$. Activities are measured in units of the waste
activity, so that the only thermodynamic parameter is the fuel activity $b$
(Table~\ref{tab:units}).

A slot is a chemical switch. Autocatalysis amplifies whichever resident is in excess,
annihilation removes the two in equal numbers and so sharpens the excess, and mirror exchange and
the reverse of annihilation, $2W\to X_i+Y_i$, work against it. We call the sign of $x_i-y_i$ the
\emph{sign} of slot $i$ and the vector of signs the \emph{word} of the compartment. The network is
deliberately symmetric under exchange of $X_i$ and $Y_i$: no word is favoured, and any preference
must be introduced explicitly, as it will be in Section~\ref{sec:selection}.

Readers who know Frank's model of spontaneous asymmetric synthesis \cite{frank} will recognize each
slot as a reversible, fuel-driven version of it. For a concrete picture one may think of the two
residents as the enantiomers of a self-replicating chiral compound that inactivate one another on
contact, as two competing self-propagating conformers of a peptide, or as the two states of a
covalent modification, each formed autocatalytically at the expense of an activated donor $F$ such
as a thioester or a polyphosphate. These are illustrations and not claims about a particular
chemistry. What matters is that the $k$ signs are carried by the relative abundances of $k$
chemically unlinked pairs. They are not positions along a polymer, and no molecule in the
compartment contains the word.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{.56\linewidth}@{}}
\toprule
Symbol & Definition & Meaning\\
\midrule
$t$ & $k_{\rm cat}[W]\,t_{\rm phys}$ & Time in units of the fuel reaction at the reference waste
concentration $[W]$\\
$p$ & $C_{\rm slot}/[W]$ & Resident concentration per slot\\
$h$ & $k_{\rm ann}/k_{\rm cat}$ & Relative rate of pair annihilation; $H=(h+1)/2$, $J=(h-1)/2$\\
$\ell$ & $k_{\rm rac}/(k_{\rm cat}[W])$ & Relative rate of first-order mirror exchange\\
$b$ & $a_F/a_W$ & Fuel-to-waste activity ratio; $\Delta\mu=RT\ln b$ for matched standard states\\
\bottomrule
\end{tabular}
\caption{Dimensionless quantities. With matched standard chemical potentials, an activity ratio
$b=5$ at $298$\,K corresponds to a drive of $3.99\kJ$ per fuel molecule \cite{iupac}. This fixes
an energy scale and nothing else: it determines neither a rate nor an error probability.}
\label{tab:units}
\end{table}

\subsection{Cycles, equilibrium and the role of volume}
A sequence of reactions that returns both residents of a slot to their initial amounts fires the
four reactions of \eqref{eq:network} net $(c+d,\;c-d,\;c,\;d)$ times for integers $c,d$, and it
converts $2c$ molecules of fuel into waste. The product of forward-to-reverse rate ratios around
such a cycle is therefore $b^{2c}$. This is the Wegscheider--Schnakenberg condition for the
network \cite{schnakenberg}: at $b=1$ every cycle is balanced and the system is at chemical
equilibrium, while for $b>1$ each turn of a cycle dissipates $2c\,RT\ln b$.

The count process requires one further decision, which matters more than it first appears.
Bimolecular rates depend on volume, and a growing compartment has no fixed volume. If one simply
substitutes a prescribed function $V(n)$ of the total count $n$ into mass-action rates, the cycle
\emph{birth of $X$, birth of $Y$, loss of a pair} acquires the rate ratio $b^2\,V(n+1)/V(n)$, so
that the stochastic model is out of equilibrium even at $b=1$ and contains a hidden drive of
purely geometric origin. The remedy is to let the volume fluctuate at fixed pressure. For an ideal
solution the osmotic pressure in units of $RT$ is the solute concentration, so one number $D$
serves as both. At pressure $D$ the volume of a compartment holding $n$ residents has density
proportional to $V^ne^{-DV}$, with mean $(n+1)/D$ and mean inverse $D/n$: the compartment swells
as it fills and its concentration stays near $D$. Averaging the mass-action rates over this law
gives, for species $X_i$ with count $x_i$,
\begin{equation}\label{eq:rates}
\begin{aligned}
 &\text{birth } b\,x_i, &&\text{loss } D\,x_i(x_i-1)/n, &&\text{mirror } \ell\,x_i,\\
 &\text{pair input } h\,(n+1)/D, &&\text{pair loss } h\,D\,x_iy_i/n,
\end{aligned}
\end{equation}
and likewise for $Y_i$. We call this the \emph{shared-volume} model: all slots occupy one phase
whose total resident concentration is $D$. In the \emph{local} model each slot is its own phase at
pressure $p$, and the rates are \eqref{eq:rates} with $(D,n)$ replaced by $(p,n_i)$, where
$n_i=x_i+y_i$. In Section~\ref{sec:local} the two directions of each local reaction are further
multiplied by a common mobility $\max(n_i,n_i')^{-\theta}$ depending on the slot totals before and
after the event.

A compartment starts with $M$ molecules in each slot. When its total count first reaches
$N=2kM$ it divides: each molecule independently joins one of two daughters with probability
$\tfrac12$. A compartment whose count reaches zero is dead. A daughter is \emph{ready} for a
given word $w\in\{-1,+1\}^k$ if, in every slot, the founder-aligned excess $d_i=w_i(x_i-y_i)$
satisfies both a fractional margin $d_i/n_i\ge\rho$ and an absolute margin $d_i\ge\eta M$; a
founder that is itself ready is called \emph{prepared}. A \emph{mission} of
length $T$ follows one line of descent, the \emph{tagged lineage}, chosen independently of the
chemistry, through $T$ divisions and succeeds if both daughters are ready at every one of them.
Inspecting both daughters is what makes this a test of transmission: a division that passes the
word to one daughter only cannot succeed by having the failed daughter discarded. Following a
single blindly chosen line keeps the number of inspected divisions at $T$, where the full tree
would have $2^T$.

\subsection{Concentration capacity}
Why should a diluted switch lose its state even when it still contains many molecules? Consider
one slot in a fixed volume, with resident concentration $p=x+y$ and signed concentration $d=x-y$,
in the deterministic limit. With $H=(h+1)/2$ and $J=(h-1)/2$, the rate equations are
\begin{equation}\label{eq:slot}
 d'=d\,(b-2\ell-p),\qquad p'=b\,p-Hp^2+Jd^2+2h ,
\end{equation}
and the fractional contrast $r=d/p$ therefore obeys
\begin{equation}\label{eq:G}
 \frac{d}{dt}\log|r| \;=\; G(p,r)\;:=\;-2\ell-\frac{2h}{p}+Jp\,(1-r^2).
\end{equation}
The fuel activity has cancelled: common growth or dilution does not change a ratio. What remains
is a competition between the sharpening term $Jp(1-r^2)$, which is proportional to concentration
because annihilation is bimolecular, and two blurring terms. Mirror exchange blurs at the constant
rate $2\ell$. The reverse pair input adds $X$ and $Y$ in equal amounts at a rate independent of
the residents, so its relative effect, $2h/p$, grows as the slot is diluted. A contrast $\rho$ can
be held only where $G(p,\rho)\ge0$, that is, for $p$ at least
\begin{equation}\label{eq:prho}
 \prho=\frac{2\bigl(\ell+\sqrt{\ell^2+h(h-1)(1-\rho^2)}\bigr)}{(h-1)(1-\rho^2)} .
\end{equation}

\begin{theorem}[Thermodynamic balance and concentration capacity]\label{thm:capacity}
Let $h>1$ and $\ell>0$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[\textup{(i)}] \textup{{Balance.}} Every reaction in \eqref{eq:network} conserves unit mass,
and every internal cycle has rate ratio $b^{2c}$. At $b=1$ the shared-volume count process is
reversible with respect to the weights $n!\,D^{-n}/\prod_i x_i!\,y_i!$, and the local process with
respect to $\prod_i n_i!\,p^{-n_i}/(x_i!\,y_i!)$, for every $k$, every state, every mobility
exponent $\theta$ and every factor $1+e_i$ applied to both directions of a reaction.
\item[\textup{(ii)}] \textup{{Capacity.}} Let $0<\rho<1$. In one shared volume with total
concentration at most $D$, a stationary state with founder-aligned contrast at least $\rho$ in
every slot exists for some feed $b$ if and only if $D\ge k\prho$, and the criterion is the same
for each of the $2^k$ words. In separate volumes the same words exist if and only if each local
concentration may reach $\prho$, whatever the value of $k$.
\item[\textup{(iii)}] \textup{{Washout.}} If $D<k\prho$ and the concentrations of the slots sum
to at most $D$ on a time interval, then the slots cannot all keep contrast $\rho$ for longer than
$\log(1/\rho)\,/\,[-G(D/k,\rho)]$.
\item[\textup{(iv)}] \textup{{Attraction.}} Let $B=b-2\ell$ with $JB>2\ell$ and
$Z=B^2-4(\ell B+h)/(h-1)>0$. In each sign sector of \eqref{eq:slot} the function
$V=\tfrac12(p-B)^2+\tfrac J2\,(d^2-Z-Z\log(d^2/Z))$ satisfies
$V'=-[H(p+B)-b]\,(p-B)^2\le0$ with a positive bracket, and the polarized equilibrium
$p=B$, $d^2=Z$ attracts the whole open sector.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
Part (i) is a direct verification, one reaction at a time; the mobility and the perturbation
cancel because they multiply both directions. For (ii) and (iii) the essential fact is that
$G(p,\rho)$ is increasing and \emph{concave} in $p$. If every slot has contrast at least $\rho$,
then $G(p_i,r_i)\le G(p_i,\rho)$, and by concavity the average of $G(p_i,\rho)$ over slots is at
most $G(\bar p,\rho)\le G(D/k,\rho)$. At a stationary state each $G(p_i,r_i)$ vanishes, forcing
$D/k\ge\prho$; conversely $p_i=\prho$, $d_i=\pm\rho\,\prho$ and $b=\prho+2\ell$ make both
equations of \eqref{eq:slot} vanish for any choice of signs. Below capacity, the mean of
$\log r_i$ starts at most at $0$, must stay above $\log\rho$, and decreases at rate at least
$-G(D/k,\rho)>0$, which gives (iii). Part (iv) is a computation with \eqref{eq:slot};
the sublevel sets of $V$ are compact in the open sector and the only invariant set on $p=B$ is the
equilibrium. Details are in Appendix~B.
\end{proof}

The theorem identifies the first budget. One well-mixed compartment storing $k$ bits must hold a
total concentration that grows in proportion to $k$ (Figure~\ref{fig:capacity}A), and the price
per bit diverges as the required contrast approaches one (Figure~\ref{fig:capacity}B). Separate
phases avoid this cost entirely. One might conclude that spatial separation is simply the better
design. Section~\ref{sec:local} shows that it solves the storage problem and creates an
inheritance problem.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig2_capacity.pdf}
\caption{Concentration capacity. \textbf{A}, stationary concentration required to hold every word
at contrast $\rho=\tfrac12$ with $h=3$, $\ell=\tfrac34$, for which $\prho=4$: a shared phase
needs $k\prho$, separate phases need $\prho$. \textbf{B}, the threshold $\prho$ of
\eqref{eq:prho} at $h=3$. \textbf{C}, the fuel activity at which the most probable signed count
of a single slot ($h=3$) in a fixed volume $v$ changes from a central mode to a pair of polarized modes,
located by exact stationary computation with certified truncation error; dashed lines are the
deterministic thresholds. Finite volumes shift the transition in a direction that depends on $v$.}
\label{fig:capacity}
\end{figure}

\paragraph{Scope.} Parts (ii)--(iv) concern the deterministic rate equations, which describe the
count process in the limit of large copy number at fixed concentration. They say what
compositions exist and attract. They say nothing yet about a division, where the counts are
halved at random; that is the subject of the next two sections.

\section{Emergence and inheritance in a shared volume}\label{sec:shared}

Suppose the concentration cost is paid: the $k$ slots share one phase at total concentration
$D=kp$ with $p$ fixed. Write $P_i=Dn_i/n$ and $S_i=D(x_i-y_i)/n$ for the concentration and signed
concentration of slot $i$. As the compartment grows these obey, in the limit of large counts,
\begin{equation}\label{eq:shared}
 \dot P_i=F_i-gP_i,\qquad \dot S_i=(b-2\ell-P_i-g)\,S_i,\qquad
 F_i=bP_i+2h-HP_i^2+JS_i^2,
\end{equation}
where $g=\overline{F}/p$ is the instantaneous growth rate of the total count and overbars denote
averages over slots. The states that carry a word are $P_i=p$, $S_i=\pm s$, and three numbers
govern everything that follows:
\begin{equation}\label{eq:rates-a-lambda}
 a=Jp-2\ell-\frac{2h}{p},\qquad \lambda=b-2\ell-p,\qquad s^2=\frac{pa}{J}.
\end{equation}
Here $a=G(p,0)$ is the rate at which a small contrast grows, and $\lambda$ is the growth rate of
a polarized compartment. A polarized, growing state exists exactly when $a>0$ and $\lambda>0$;
its contrast is $r_*=s/p=\sqrt{a/(Jp)}$. Since concentrations stay fixed there while all counts
grow by the common factor $e^{\lambda t}$, we call it a \emph{polarized ray}. The unpolarized
state $S=0$ grows at the different rate
$g_0=\lambda-a$, which may have either sign. It is smaller than $\lambda$ because an even mixture
is where unlike residents meet most often and annihilation is most wasteful. When $g_0<0$ a
compartment without a word shrinks under a feed on which a compartment with a word grows, so
that polarization is then a condition for growth and not only for memory.

\subsection{An identity chosen by noise}
A compartment that starts with equal numbers of $X_i$ and $Y_i$ in every slot has no word. The
deterministic equations keep it that way for ever, since $S_i=0$ is invariant. Only fluctuations
can break the symmetry, and they must do so in every slot, by amounts that differ from slot to
slot and are at first of relative size $M^{-1/2}$. Two things could go wrong. A slot whose
fluctuation happens to be small might be left behind while the others polarize and dilute it.
And the growth rate $g$, which multiplies everything, depends on all the slots at once and has no
definite sign.

Both difficulties are removed by measuring every slot against the geometric mean of the signed
magnitudes,
\begin{equation}\label{eq:gm}
 \gm=\Bigl(\prod_{i=1}^k|S_i|\Bigr)^{1/k},\qquad A_i=\frac{P_i-p}{\gm},\qquad
 V_i=\frac{|S_i|}{\gm}.
\end{equation}
By \eqref{eq:shared}, $\dot\gm/\gm=\lambda-g$, because the $P_i$ average to $p$. Dividing by
$\gm$ therefore subtracts from every slot exactly the common dilution, and one finds
\begin{equation}\label{eq:energy}
 \frac{d}{dt}\;\frac{\overline{A^2}+J\,\overline{V^2}}{2}
 \;=\;-\,\overline{\bigl(HP_i+Jp-2\ell\bigr)A_i^2}\;\le\;0 .
\end{equation}
The growth rate has cancelled identically, and the coefficient on the right is positive whenever
$a>0$. The left side bounds every ratio $|S_i|/\gm$, and since these ratios have product one, none
of them can tend to zero: no slot is left behind. The identity holds throughout each open sign
orthant, far from any equilibrium, which is what makes it useful for a compartment that has only
just left the symmetric state.

\begin{theorem}[Emergence and shared-volume inheritance]\label{thm:shared}
Fix $h>1$, $\ell>0$, $p$ and $b$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[\textup{(i)}] \textup{{Emergence.}} Let $a>0$ and $\lambda>0$, fix $k$ and $\varepsilon>0$,
and start from $x_i=y_i=M/2$ in every slot. For all sufficiently large $M$, with probability at
least $1-\varepsilon$ the tagged lineage has a ready newborn of some word within
$C_{k,\varepsilon}\log M$ divisions, and conditional on this the word is uniformly distributed
over the $2^k$ possibilities.
\item[\textup{(ii)}] \textup{{Inheritance.}} There are margins $\rho,\eta>0$ and constants
$C,c>0$, independent of $k$, $M$, $T$ and the word, such that a prepared founder of any word
fails a mission of length $T$ with probability at most $C\,k\,T\,e^{-cM}$, if and only if $a>0$
and $\lambda>0$. On that branch every $\rho<r_*$ is admissible.
\item[\textup{(iii)}] \textup{{Necessity of the logarithm.}} For any parameters, if a mission of
length $T$ succeeds with probability at least $1-\delta$, $0<\delta\le\tfrac12$, then
\begin{equation}\label{eq:lower}
 2M\;\ge\;\log_2\frac{kT}{-\log(1-\delta)}-\frac1k .
\end{equation}
\item[\textup{(iv)}] \textup{{Criticality.}} If $a\le0$ or $\lambda\le0$, then for every choice
of positive margins there is a fixed mission length $T$ whose failure probability is not
exponentially small: $-M^{-1}\log\Prob(\text{failure})\to0$ as $M\to\infty$.
\end{enumerate}
Consequently, on the growing polarized branch the copy number per slot needed for a mission is
$\Theta(\log(kT/\delta))$.
\end{theorem}

\begin{proof}[Idea of the proof]
\emph{Emergence.} Over a fixed number of divisions the rescaled signed counts converge to a
non-degenerate Gaussian limit by Kurtz's theorem \cite{kurtz}; the binomial split alone gives
each coordinate positive variance. A sufficiently long initial block therefore makes every
$|S_i|$ large compared with one further division's noise, at any fixed confidence. From then on
the instability does the work: each signed magnitude grows geometrically, the tolerated tracking
error can be allowed to grow linearly in the number of divisions, and the resulting failure
probabilities are summable. When the maximal contrast reaches a fixed small level, after
$O(\log M)$ divisions, identity \eqref{eq:energy} carries the state to the polarized point. If
$g_0\le0$ the symmetric compartment at first shrinks and its relative noise grows, but the signal
grows faster because $2a+g_0=a+\lambda>0$. Uniformity of the word is exact: the law of the
process is invariant under the group of $2^k$ slot reflections, and a reflection-invariant
distribution on words is uniform.

\emph{Inheritance.} Near the polarized state the centred variables
$U_i=P_i-p$ and $V_i=\sqrt J\,(S_i-\bar S)$ of each slot satisfy
\begin{equation}\label{eq:linear}
 \begin{pmatrix}\dot U_i\\ \dot V_i\end{pmatrix}=
 \begin{pmatrix}-L&2q\\-q&0\end{pmatrix}\begin{pmatrix}U_i\\ V_i\end{pmatrix},
 \qquad L=hp-2\ell>0,\quad q=\sqrt J\,s .
\end{equation}
A surplus of slot $i$ slows the growth of its own signed inventory, because all slots compete for
the same volume; this is the restoring force. The quadratic form with matrix
$\bigl(\begin{smallmatrix}3q^2&-Lq\\-Lq&6q^2+L^2\end{smallmatrix}\bigr)$ is positive definite and
decreases at rate $4Lq^2(U_i^2+V_i^2)$, the same for every slot, and the slots are coupled only
through averages. Hence a neighbourhood of the polarized state is entered strictly, with room to
spare, before the earliest possible division; an exponential concentration inequality for the
count process over that bounded time (Lemma~A.1) and a binomial bound for the split transfer the
margin to both daughters, with failure $Cke^{-cM}$ per division.

\emph{Lower bound.} A daughter that receives no molecule of some slot has lost that slot. A
daughter receives at least one molecule of every slot with probability at most
$\prod_i(1-2^{-n_i})\le\exp(-k\,2^{-n/k})$ by convexity, and $n\le2kM+1$ at division. Multiplying
conditional probabilities over $T$ divisions gives \eqref{eq:lower}.

\emph{Criticality.} Off the branch, either the contrast decays below any margin before a late
division, or the compartment does not grow. In the latter case, lowering the fuel activity by
$\epsilon$ is a change of measure of relative entropy $O(M\epsilon\log(1/\epsilon))$ under which
the compartment shrinks to a small count and dies; letting $M\to\infty$ and then
$\epsilon\to0$ shows the failure rate is subexponential. Appendix~B has the details, including
the case of a tangential crossing.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig3_emergence_shared.pdf}
\caption{Emergence and inheritance in a shared volume. \textbf{A}, fraction of founders whose
tagged lineage has entered a polarized neighbourhood, for mature symmetric founders and for
founders consisting of a single unlike pair ($b=5$, $M=32$, 24 founders per condition; dead and
unentered founders remain in the denominator). \textbf{B}, words selected by the $k=2$ mature
founders. \textbf{C}, fraction of whole words kept by both daughters through three divisions at
$k=4$, $D=9$, a slice on which $a<0$ and contrast is eventually lost; the two fuel activities
lie on either side of the three-division threshold (bars: 95\% Wilson intervals, 32 trials). \textbf{D}, mean fraction of
slots failing in either daughter through three divisions on the growing polarized branch
($p=3$, $b=3.4$), for $k=1$ to $32$ (12 founders per point).}
\label{fig:shared}
\end{figure}

\subsection{What the simulations show, and what they cannot}
Figure~\ref{fig:shared} illustrates each part of the theorem on the actual count process. With
$M=32$ and $b=5$, all 24 mature symmetric founders acquired a word for both $k=2$ and $k=4$; nine
tenths had done so within 3 and 10 divisions respectively, and the selected words are
compatible with the uniform law (panel B). The dashed curves show a different regime. A founder
consisting of one unlike pair is not covered by part (i): its first reaction kills it with
probability $24/49$ for $k=2$ and $48/73$ for $k=4$, whatever the value of $M$, and only 10 and 6
of 24 such founders reached a polarized state. There is a positive probability of establishment
from a single pair, uniformly in $M$, and a positive probability of death; the high-confidence
statement belongs to mature founders.

For inheritance, the dependence on $k$ in panel D is the logarithm of
Theorem~\ref{thm:shared}: at $k=32$, doubling the copy number from 220 to 440 reduced the mean
fraction of failing slots from $0.169$ to $0.042$. Part (iv) is visible in a subtler way. At the
boundary $\lambda=0$ with $p=3$, $h=3$, $\ell=\tfrac18$, a fully polarized founder survived its
first division with probability $98.05\%$ at $M=4$ and $98.83\%$ at $M=32$. These are high
numbers, and they scarcely improve: the failure exponent per copy, $-M^{-1}\log\Prob(\text{failure})$,
was $0.984$, $0.514$, $0.273$, $0.139$ at $M=4,8,16,32$, halving with each doubling of $M$ as the
theorem requires. A single high success rate does not distinguish a hereditary regime from a
critical one; the scaling with copy number does.

Panel C makes the same point from the other side of the storage threshold. With $k=4$ slots at
$D=9$ each slot has concentration $p=2.25$, for which $a<0$: by Theorem~\ref{thm:capacity} no word
is stationary, and contrast is lost in the long run at any feed. Yet at $b=4.2$ and $M=1024$ a
fully polarized founder kept its whole word in both daughters through three divisions in 22 of 32
trials, while at $b=3.4$ one trial in 160 succeeded over all five copy numbers. Fast growth and a large copy number carry
an existing contrast through a few divisions before it decays. A short experiment below capacity
can therefore look hereditary, and only a longer mission, or the concentration itself, shows that
it is not.

\paragraph{Scope.} Part (i) is proved for fixed $k$, and its constant depends on $k$ and
$\varepsilon$. The constants of part (ii) are uniform in $k$ but are not sharp: the explicit
values obtained from the proof at one parameter point (Appendix~B) establish finiteness and are
far too small to predict a copy number. The trials in Figure~\ref{fig:shared} are small. Twelve
successes in twelve trials give a one-sided 95\% lower confidence limit of only $0.78$, and we do
not use them to estimate reliability.

\input{sections_4_8}

\ifdefined\MainOnly\else
\input{Appendices_Unified}
\fi

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\prho}{p_{\rho}}                     
\newcommand{\gm}{\zeta}                          
\newcommand{\per}{\varrho}                       
\newcommand{\perstar}{\varrho_{*}}               
\newcommand{\Natt}{\mathcal{N}}                  
\newcommand{\Pbar}{\bar{P}}                      
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\kJ}{\,\mathrm{kJ\,mol^{-1}}}

%% file: sections_4_8.tex
\section{Phases of bounded density}\label{sec:local}

The shared volume pays for its heredity twice: in concentration, by Theorem~\ref{thm:capacity},
and in a restoring force that exists only because all slots compete for the same space. Suppose
instead that each slot is its own phase, a droplet or domain held at internal concentration $p$
whatever its size. The total concentration is then $p$ for every $k$, and each slot is as
polarized as it would be alone. Is anything lost?

What is lost is the comparison between slots. In the local model the founder-aligned excess of
slot $i$ has drift
\begin{equation}\label{eq:localdrift}
 \mathcal{L}\,d_i=\lambda\,d_i+p\,\frac{d_i}{n_i},
\end{equation}
which contains no reference to any other slot. Two slots therefore grow by the same exponential
factor, and their ratio does not change at all: the \emph{share} of the compartment held by each
slot is neutral. At every division the binomial split displaces each share by an amount of
variance of order $1/M$, and nothing in the following cycle brings it back. The shares perform
an unbiased random walk, and after about $M$ divisions some slot has drifted to a small fraction
of the compartment, where its sign is at the mercy of the next split. The mechanism is the same
as neutral drift of allele frequencies in a finite population \cite{moran}, with slots in the
place of alleles and divisions in the place of generations.

The theorem below takes this design in three versions. In the first, reaction rates are
proportional to the volume of a phase, as in a homogeneous droplet. In the second, the material
of a parent is carried by discrete \emph{sites}, which one may picture as granules, sub-droplets
or scaffold particles, each of which goes whole to one daughter together with the volume and the
molecules it holds. In the third, reactions are limited by an interface. Every rate of the local
model is proportional to the size $n_i$ of the phase at fixed composition, so multiplying it by
$n_i^{-\theta}$ makes the turnover of a phase scale as $n_i^{1-\theta}$. The value
$\theta=\tfrac13$ is catalysis at the surface of a droplet of constant density, whose area grows
as $n_i^{2/3}$, and $\theta=1$ is a fixed amount of catalyst, whatever the size of the phase. Because the factor multiplies
both directions of each reaction, it leaves every equilibrium where it was.

\begin{theorem}[Bounded-density phases]\label{thm:local}
Let each slot be a separate phase at pressure $p$, with division at total count $2kM$, and let
$a>0$, $\lambda>0$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[\textup{(i)}] \textup{{Volume-proportional rates, $\theta=0$.}} For fixed $k\ge2$ and fixed
confidence, the copy number per slot that is necessary and sufficient for a mission of length $T$
is $\Theta(T)$. Moreover, for every fixed $c>0$, the mutual information between the founder's
word and the complete count vector of a tagged descendant at depth $\lceil e^{cM}\rceil$ tends to
zero as $M\to\infty$, uniformly over prior distributions of the word.
\item[\textup{(ii)}] \textup{{Inherited domains.}} If instead each daughter receives, with the
molecules, a domain of volume $v$ for every slot, the domains grow from $v$ to $2v$ under a
common dilution rate confined to a fixed interval, and the fuel activity exceeds the isolated
polarization threshold by a fixed amount, then a mission fails with probability at most
$C\,k\,T\,e^{-cv}$. This hypothesis concerns the joint inheritance of material and counts and
cannot be verified from their separate distributions: there are two assignments of signed excess
to the sites of a parent, with identical distributions of volume, of count and of excess in the
daughters, whose probabilities of joint failure are $2^{-(m+1)}$ and $\tfrac12+2^{-(m+1)}$ for
every number $m\ge1$ of ordinary sites.
\item[\textup{(iii)}] \textup{{Interfacial rates, $0<\theta\le1$.}} If both directions of every
reaction of slot $i$ are multiplied by $\max(n_i,n_i')^{-\theta}$, then a displacement of the
shares contracts by the factor $2^{-\theta}$ and a displacement of contrast by $2^{-2a/\lambda}$
in each division cycle, and the copy number per slot for a mission is again
$\Theta(\log(kT/\delta))$, at total concentration $p$ independent of $k$; the doubling time is of
order $M^{\theta}$. If mirror exchange alone keeps its volume-proportional rate and $g_0>0$, the
equal-droplet polarized cycle of the rate equations exists and attracts exactly when
\begin{equation}\label{eq:ceiling}
 M^{\theta}<\frac{A\,\theta\log2}{2\ell\,(2^{\theta}-1)},\qquad A=Jp-\frac{2h}{p}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
\emph{Part (i).} While two excesses are both of order $M$, their relative share has mean
displacement $O(1/M)$ per division and variance bounded above and below by multiples of $1/M$; the
lower bound comes from the split itself and cannot be cancelled by earlier chemistry. A bounded
exponential function of the share converts the variance into an $O(M)$ bound on the expected time
to leave the ready set, and a maximal inequality gives the matching bound in the other direction.
For the information statement, a change of measure makes a visit of any given slot to low excess
possible within a finite block of divisions at arbitrarily small exponential cost per copy; from
such a state the laws of the next counts started from a word and from its reflection overlap, and
repeating the argument over exponentially many generations merges them.

\emph{Part (ii).} With inherited domains the concentration of each slot is restored by dilution
into a domain of known size, so the argument of Theorem~\ref{thm:shared} applies slot by slot. For
the counterexample, take $m$ ordinary sites with volume, count and signed excess $(4,4,2)$ and
two large sites with volumes and counts $8m$ and $4m$; give the large sites excesses $4m$ and
$2m$ in that order, or in the reverse order. Each site goes to one daughter by a fair coin, and a
daughter is ready if it has positive count and contrast at least $\tfrac25$. In the first
assignment a daughter fails only if it is empty. In the second, a daughter that receives the
larger site without the smaller falls below the margin, which happens whenever the two large sites
separate. The marginal distributions agree because each records only which sites a daughter
received.

\emph{Part (iii).} On a polarized ray the rescaled count $u_i=n_i/M$ of each slot satisfies
$\dot u_i=\lambda u_i^{1-\theta}$, so that $u_i^{\theta}$ increases at the same constant rate in
every slot: a sublinear rate lets small droplets catch up. Two droplets born at sizes
$1\pm\epsilon$ reach doubled total size and are halved at sizes $1\pm2^{-\theta}\epsilon$, to first
order. The contrast relaxes independently with multiplier $2^{-2a/\lambda}$, the return map is
triangular, and a weighted maximum norm makes it a contraction uniformly in $k$. After the time
change $t\mapsto M^{\theta}t$ the concentration lemma applies as before. For \eqref{eq:ceiling},
with bulk exchange the contrast $r$ of an equal-droplet state at local count $m$ obeys
\[
 (g_0+Jpr^2)\,\frac{d\log r}{d\log m}=A-2\ell\,m^{\theta}-Jpr^2 ,
\]
in which the exchange term grows with the droplet. The quantity $g_0\log r+\tfrac12Jpr^2$ has a
displacement over one doubling that is strictly decreasing in the initial contrast, tends to
$A\log2-2\ell M^{\theta}(2^{\theta}-1)/\theta$ as $r\to0$ and is negative at $r=1$; a positive
periodic contrast exists exactly when the limit is positive. Details are in Appendix~D.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig4_bounded_density.pdf}
\caption{Phases of bounded density. \textbf{A}, total variation distance between the laws of the
complete count vector of a tagged descendant started from founders of even and of odd parity
($k=2$, local pressure $p=3$, $\theta=0$), computed exactly from the first-passage kernel.
\textbf{B}, joint failure probability of the two site assignments of Theorem~\ref{thm:local}(ii),
which have identical marginal distributions. \textbf{C}, contraction of a share displacement per
division cycle: the line is $2^{-\theta}$, the circles are the rate equations with a displacement
of $10^{-4}$. \textbf{D}, gain of a small contrast over one doubling with bulk mirror exchange
($A=2.5$, $\ell=\tfrac18$, $g_0=1.5$), at $0.5$, $0.99$, $1.01$ and $2$ times the critical
newborn count of \eqref{eq:ceiling}.}
\label{fig:local}
\end{figure}

The three parts form a trilemma for any design that stores composition in separate phases. With
rates proportional to volume the design is cheap in concentration and forgets its word at a rate
that only a linear copy number can slow (Figure~\ref{fig:local}A). With inherited domains it is
reliable, but only granted a material fact about how domains and their contents are partitioned
\emph{together}, which no measurement of either alone can establish (Figure~\ref{fig:local}B). With
rates limited by an interface it recovers the logarithmic copy law by a physical mechanism,
because a reaction rate that grows more slowly than volume favours the smaller droplet
(Figure~\ref{fig:local}C). This last regime carries a price of its own. The doubling time grows
as $M^{\theta}$, and if any blurring process continues to act through the bulk, its effect
accumulated over a whole growth cycle eventually exceeds the sharpening. For $A=2.5$,
$\ell=\tfrac18$ and $\theta=\tfrac13$ the critical newborn count is $702.41$; at $0.99$ and $1.01$
times this value the computed gains of a small contrast over one doubling are $1.0039$ and
$0.9962$ (Figure~\ref{fig:local}D). A polarized droplet of this kind has a maximal size.

Part (ii) also contains a constructive message. For site-wise partition with additive
measurements, joint failure of the two daughters is governed, up to a factor $2^{-(m+1)}$ and an
exponentially small error, by the event that the slack of some readiness condition is smaller than
the sum of its $m$ largest site contributions (Appendix~D). Heredity in such a system is decided
by the few largest indivisible carriers, and a companion bound shows that restoring unequal
shares between divisions requires an equal amount of material redistribution.

\paragraph{Scope.} Part (i) is proved for fixed $k\ge2$, and its constants may depend on $k$.
Part (ii) is conditional on the inheritance of domains by both daughters. In part (iii) the
contraction, the logarithmic law and the threshold \eqref{eq:ceiling} assume that each phase has
volume $n_i/p$; the threshold is a statement about the rate equations for equal droplets. No
phase separation is derived here from molecular interactions.

\section{Which word divides first?}\label{sec:selection}

So far the model has been perfectly symmetric, and no word has been better than another.
Selection requires a difference, and the difference must be introduced without creating a hidden
source of free energy. We multiply \emph{both} directions of the reaction $F+X_i\rightleftharpoons
2X_i$ by $1+e_i$, with $e_i\ge0$. By Theorem~\ref{thm:capacity}(i) the equilibrium at $b=1$ and
every cycle ratio are unchanged: the perturbation is purely kinetic, a better catalyst and not a
richer fuel. A slot of positive sign now grows slightly faster, and a word is the fitter the more
of its perturbed slots are positive.

Three distinct things could be meant by saying that a fitter word is selected. Its compartments
may grow faster in the long run; a compartment carrying it may divide before a competitor born
at the same moment; or a single newcomer carrying it may take over a population, which we model as a reactor with a fixed number of positions, each holding one
compartment. The first is a
property of a differential equation, the second of a pair of first-passage times, and the third
depends in addition on how old the residents are. The theorem below treats them in turn, after a
warning that precedes all three: any removal process that acts on compartments before they
divide, such as the outflow of a continuously fed reactor, puts a floor under the failure
probability that no copy number can lower.

\begin{theorem}[Selection among words]\label{thm:selection}
Let $a>0$ and $\lambda>0$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[\textup{(i)}] \textup{{Washout floor.}} Let compartments be removed independently at rate
$\gamma>0$, and let $\tau$ be the division time of the unperturbed process. The probability that
a parent survives to divide into two ready daughters is $\E[\ind_A e^{-\gamma\tau}]$, where $A$ is
the event of two ready daughters. If $\tau\to t_w$ in probability, this tends to
$e^{-\gamma t_w}<1$. At $h=3$, $\ell=\tfrac18$, $p=4$, $b=5$ and for every $n_0=kM$, the failure
probability at the first division is at least $(1-e^{-\gamma/98})(1-e^{-0.318147\,n_0})$.
\item[\textup{(ii)}] \textup{{Growth.}} For fixed $k$ and sufficiently small $e_i$, every word $w$
has a unique polarized ray near the unperturbed one, with growth rate
\begin{equation}\label{eq:growth}
 g(w)=\lambda+\frac1k\sum_{i=1}^k\frac{e_i\,f_i}{S_i},\qquad f_i=X_i(b-X_i),\quad
 X_i=\tfrac12(P_i+S_i).
\end{equation}
Changing the sign of slot $i$ from negative to positive increases $g$ by at least $c_ie_i/2$, where
$c_i=[X_+(b-X_+)+X_-(b-X_-)]/(ks)$ and $X_\pm=(p\pm s)/2$. Two compartments started in small
neighbourhoods of the newborn states of two such words divide in the order of their growth rates
except with probability $C\,k\,e^{-cM}$.
\item[\textup{(iii)}] \textup{{Encounters.}} In a reactor of two positions, in which at each
division one daughter replaces its parent and the other replaces the occupant of a uniformly
chosen position, a compartment of the faster word that meets its own sister of the slower word
at birth becomes the common ancestor with probability at least $\tfrac58-o(1)$, and one that
meets a sufficiently old resident does so with probability at most $\tfrac38+o(1)$.
\item[\textup{(iv)}] \textup{{Invasion law.}} Let the newcomer divide with period $\tau_f$ and the
resident with period $\tau_s$, let the resident's age at the encounter be uniformly distributed,
and put $\per=\tau_f/\tau_s$. In the limit of deterministic periods the newcomer's lineage takes
over with probability
\begin{equation}\label{eq:invasion}
 \Pbar(\per)=\sum_{m\ge1}2^{-m-\lfloor m\per\rfloor}\Bigl(1-\tfrac12\{m\per\}\Bigr),
\end{equation}
where $\{\cdot\}$ is the fractional part. $\Pbar$ is continuous and strictly decreasing,
$\Pbar(\tfrac12)=\tfrac47$, $\Pbar(\tfrac35)=\tfrac{661}{1275}$, $\Pbar(\tfrac23)=\tfrac{15}{31}$
and $\Pbar(1)=\tfrac13$. Hence $\Pbar(\per)>\tfrac12$ if and only if $\per<\perstar$, for a unique
$\perstar\in(\tfrac35,\tfrac23)$; numerically $\perstar=0.63554221\ldots$.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
\emph{(i)} Condition on the chemical path and integrate the independent removal time. For the
explicit floor, a parent needs at least $n_0/2$ upward events to double, their total rate is at
most $(49/4)n_0$, and a Chernoff bound for a Poisson variable shows that division before time
$1/98$ has probability at most $e^{-0.318147\,n_0}$.

\emph{(ii)} The perturbed ray solves $F_i+e_if_i=gP_i$ and
$(b-2\ell-P_i-g)S_i+e_if_i=0$ with $\overline P=p$; the implicit function theorem continues the
stable unperturbed ray. Dividing the second equation by $S_i$ and averaging over slots, the
unknown densities cancel against $\overline P=p$ and \eqref{eq:growth} results. The formula is
exact, including the displacement of every slot. For the gain, note that at $e_i=0$ the two words
that differ only in slot $i$ have \emph{equal} growth rates whatever the other perturbations are,
by the reflection symmetry of that slot. The difference therefore vanishes at $e_i=0$, its
derivative there is $c_i$, and the mean value theorem gives $c_ie_i/2$ on an interval where the
derivative stays above $c_i/2$. The ordering of division times follows from the concentration
lemma applied over the time gap.

\emph{(iii)} With two positions each division is decisive with probability $\tfrac12$, so the
$j$th division in the combined sequence decides the outcome with probability $2^{-j}$. A faster
newborn facing a newborn sister divides first and third at least: $\tfrac12+\tfrac18$. An old
resident can take the first and third places instead.

\emph{(iv)} Before the newcomer's $m$th division the resident has divided $\lfloor m\per\rfloor$
times, or once more with probability $\{m\per\}$; summing $2^{-\text{rank}}$ gives
\eqref{eq:invasion}. Each term is continuous and non-increasing in $\per$ and the first is
strictly decreasing, the series converges uniformly, and the values at rational points are
geometric sums. Appendix~E gives the details.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig5_selection.pdf}
\caption{Selection among words. \textbf{A}, the invasion law \eqref{eq:invasion}; open circles
mark the exact values that bracket the threshold. \textbf{B}, fraction of reactor positions
occupied by the fittest four-bit word and descended through an intermediate word, starting from
the least fit word ($k=4$, $M=18$, $e_i=0.25$, $K=16$ positions; bands are one standard error over
96 independent blocks). \textbf{C}, expected number of favourable bits among living descendants
of a least-fit founder, with and without a survival advantage for favourable words.}
\label{fig:selection}
\end{figure}

The invasion law is the main surprise of this section. A newcomer that divides at exactly the
same rate as the resident does not have even odds: it wins one time in three, because it arrives
newborn while the resident is on average halfway to its next division, and in a small population
the first division counts most. To have the better chance the newcomer must divide in less than
$\perstar$ times the resident's period ($\perstar\approx 0.6355$), an advantage of more than fifty per cent in rate
(Figure~\ref{fig:selection}A). Between synchronized sisters, by contrast, any advantage suffices.
The fate of a favourable variant is therefore decided as much by the age structure of the
encounter as by the size of its advantage, and a selection coefficient that ignores age does not
exist for this process.

\subsection{Separating selection from biased variation}
An increase of favourable words in a population does not by itself demonstrate selection. In
the symmetric model, the descendants of a founder with no favourable bits acquire them by chance
in either direction, and since the founder can only improve, their mean score rises with no
selection at all (Figure~\ref{fig:selection}C). The general statement is a monotone coupling: if
every bit of a word independently becomes favourable with a probability that is raised in one
population relative to another, the expectation of every increasing score is raised. An observed
rise must therefore be compared with a control that has the same variation and no differential
reproduction.

We made this comparison in the actual count process with four arms that share one chemistry
(Figure~\ref{fig:selection}B). With $k=4$, $M=18$ and $e_i=0.25$, a reactor of $K=16$ positions
was started from the least fit word and followed for 75 divisions per position; we recorded the
fraction of positions holding the fittest word by descent through an intermediate word. In 96
independent blocks this fraction reached $77.8\%$ under full competition and $4.4\%$ in neutral
reactors with $e_i=0$. Two further arms locate the cause. In single lines of descent with no
competition at all it reached $70.9\%$: most of the rise is due to the perturbation making
favourable slots more stable within a lineage, which is biased variation and not selection. The
perturbation leaves the equilibrium at $b=1$ untouched, but a driven compartment is far from
equilibrium, and there the faster catalyst matters: a slot that a division has left nearly
balanced resolves more often to the positive sign, and a positive slot is harder to dislodge. No
comparison between compartments enters.
When parents in the reactor were chosen to divide in uniformly random order, preserving every
chemical outcome and removing only the priority of faster compartments, it reached $71.6\%$. The
contribution of the division race itself is the difference between full competition and this
arm, $6.2$ percentage points (paired 95\% interval $0.7$ to $11.6$). Selection among compartments
is present and is the smaller of the two effects. An earlier run at $M=10$, $e_i=0.12$ showed no
enrichment after 500 divisions ($0.172$ against $0.180$ neutral).

\paragraph{Scope.} Part (ii) holds for fixed $k$ and small perturbations, and the division order
is established with high probability for large $M$; at $k=4$, $e_i=0.04$, $M=128$ adjacent words
were observed to divide in the reverse order in $31$ to $48$ per cent of trials, so the growth
gap is far from resolved at that copy number. Parts (iii) and (iv) concern two positions;
\eqref{eq:invasion} is the limit of deterministic periods. No sweep time in a large population is
derived.

\section{Competition with a digital template}\label{sec:takeover}

The compositional system studied so far is one hereditary architecture. The other, which every
known organism uses, stores a word as a sequence and copies it position by position. Cairns-Smith
called the replacement of one hereditary material by another a genetic takeover
\cite{cairnssmith}, and the transition from collective to template inheritance stands first among
the major transitions in evolution \cite{szathmary}. When should a template lineage that appears
among compositional compartments be expected to replace them?

The question has no answer until the two are made to draw on the same material, since otherwise
their rates cannot be compared. We let one compositional newborn and one template of length $k$
share a conserved stock of monomer. Every resident molecule and every symbol of every finished or
unfinished copy is a unit of this stock; free units are consumed by each addition, and failed
copies, removed residents and displaced compartments return theirs. All rates are multiplied by a
common activity $\alpha(F)$ of the free stock, so that measuring time in the operational clock
$du=\alpha(F)\,dt$ removes it from the order of events. The template incorporates one unit at a
time at total rate $v_T$; each position is copied correctly with probability $s/(1+s)$, where $s$
is the specificity of the copying chemistry, so that a complete copy is faithful with probability
$q=[s/(1+s)]^k$. A faithful copy replaces the occupant of a uniformly chosen position, and so
does a daughter of the compositional compartment, which divides by its own threshold rule. The original, or master, template is protected: its own erroneous copies are discarded and never
corrupt or displace it, and only a compositional daughter can remove it. The
outcome observed is which architecture first holds both positions.

\begin{theorem}[Template competition]\label{thm:takeover}
For the shared-stock competition between one compositional compartment and one template of
length $k$ in a reactor of two positions, the following hold.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[\textup{(i)}] \textup{{Conservation.}} Every event of the shared-stock process leaves the
total number of units unchanged.
\item[\textup{(ii)}] \textup{{Fixation.}} Let $\Natt$ be the number of complete template attempts
finished before the first compositional division that replaces the template. Then the template
fixes with probability
\begin{equation}\label{eq:fixation}
 \Psi(q)=1-\E\bigl(1-\tfrac q2\bigr)^{\Natt},
\end{equation}
which is continuous and, if $\Natt\ge1$ with positive probability, strictly increasing in $q$. If
$\Psi(0+)<\tfrac12<\Psi(1)$ there is a unique critical fidelity $q_*$, and the template has the
better chance exactly when the specificity exceeds $s_*=q_*^{1/k}/(1-q_*^{1/k})$. If
$\Psi(1)\le\tfrac12$, no specificity gives the template the better chance.
\item[\textup{(iii)}] \textup{{Throughput law.}} Let $\tau_C$ be the compositional doubling time
and $\nu=v_T\tau_C/k$ the number of genome lengths the template incorporates per compositional
doubling. In the limit of large copy number followed by long templates, for integer $\nu=n\ge1$
and $z=1-q/2$,
\begin{equation}\label{eq:integer}
 1-\Psi_\infty(q)=\frac{z^{\,n-1}(1+z)}{2\,(2-z^{\,n})} .
\end{equation}
At perfect fidelity $\Psi_\infty\le\tfrac13$ for every $\nu<1$, $\Psi_\infty=\tfrac12$ at $\nu=1$,
and $\Psi_\infty\ge\tfrac23$ for every $\nu>1$. For integer $n\ge2$ the critical fidelity is
$q_\infty=2(1-z_*)$, where $z_*$ is the unique root of $2z^n+z^{n-1}=2$ in $(\tfrac12,1)$, and
$s_{*}/k\to1/(-\log q_\infty)$ as $k\to\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
Part (i) is bookkeeping. For (ii), each completed attempt is faithful and aimed at the other
position with probability $q/2$, independently of the others and of the compositional clock in
operational time; the template fails to fix exactly if all $\Natt$ attempts miss. Monotonicity
is termwise. For (iii), in the large-copy limit the compositional compartment divides at
multiples of $\tau_C$ and each division replaces the template with probability $\tfrac12$, so
the decisive division is the $G$th with $\Prob(G=g)=2^{-g}$. A long template completes its
$j$th copy at a time concentrated at $j\tau_C/\nu$. If $\nu g$ is not an integer,
$\Natt=\lfloor\nu g\rfloor$; if it is, the copy and the division coincide to leading order and
fluctuations put the copy first with probability $\tfrac12$. Summing the geometric series for
$\nu=n$ gives \eqref{eq:integer}. The inequality on either side of $\nu=1$ follows by comparing
$\lfloor\nu g\rfloor$ with $g-1$ and with $g$. Appendix~F treats non-integer throughput, the
finite-count formula $[I-(1-u)R^k]^{-1}uR^k\mathbf 1$ and the finite-length correction.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig6_takeover.pdf}
\caption{Template competition. \textbf{A}, fixation probability of the template against copying
fidelity at four values of the throughput $\nu$; lines are the long-template limit, symbols the
exact finite-length law at $k=4$ and $k=32$. \textbf{B}, limiting fixation probability at perfect
fidelity as a function of throughput; it is at most $\tfrac13$ below $\nu=1$, exactly $\tfrac12$
at $\nu=1$ and at least $\tfrac23$ above. Filled circles are the isolated values at integer
throughput. \textbf{C}, critical fidelity $q_\infty$ at integer throughput $n$.}
\label{fig:takeover}
\end{figure}

The theorem replaces the single threshold of the classical error catastrophe by two conditions
of different kinds. Fidelity alone decides nothing: equation \eqref{eq:fixation} shows that what
matters is the fidelity of a copy together with the \emph{number of copies attempted} before the
competitor's next division. Throughput is the prior condition. A template that cannot
incorporate one full genome length while its compositional rival doubles loses most encounters
even if it never makes an error, and the dependence on throughput is discontinuous at $\nu=1$
(Figure~\ref{fig:takeover}B). The jump has a simple origin. At $\nu$ slightly below one the first
copy is completed just \emph{after} each competing division, at $\nu$ slightly above one just
\emph{before} it, and the first division is decisive half the time. Once the throughput condition
is met, the required fidelity falls quickly: $q_\infty=0.438$ at $\nu=2$, where
$z_*=(\sqrt{17}-1)/4$, and $q_\infty=0.210$ at $\nu=4$ (Figure~\ref{fig:takeover}C). For a single
position, $k=1$, the laws combine into the tie condition $q\nu=2\log\tfrac32$. The protection of
the master is an assumption in the template's favour, and it strengthens the negative half of
the result: even a template that cannot be lost through its own errors gains no advantage unless
$\nu>1$.

\paragraph{Scope.} The result concerns the first fixation of an architecture in a reactor of two
positions, starting from one founder of each kind, with a protected master template. The limit in
(iii) is taken in the order stated. At finite length and integer throughput the critical fidelity
differs from $q_\infty$ by a term of order $k^{-1/2}$, derived in Appendix~F, so the convergence
of $s_*/k$ is slow. The stock is assumed large enough that neither competitor is starved before
the decisive division.

\section{Physical scales and what should be measured}\label{sec:scales}

The model is not a description of any known chemistry, and its parameters have not been measured
for any system. It is nevertheless useful to see what its thresholds amount to in laboratory
units, and to compare the quantities it requires with those that experiments report
(Table~\ref{tab:scales}).

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{.27\linewidth}>{\raggedright}p{.33\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Quantity & Input & Translation\\
\midrule
Drive & $b=5$, $298$\,K & $\Delta\mu=3.99\kJ$ per fuel molecule\\[2pt]
Storage in one phase & $h=3$, $\ell=\tfrac34$, $\rho=\tfrac12$ & $\prho=4[W]$ per slot;
at most $\lfloor D/\prho\rfloor$ slots at total concentration $D$\\[2pt]
Size ceiling, faster exchange & $\theta=\tfrac13$, $A=2.5$, $\ell=\tfrac18$;
$M_{\rm crit}=702.4$ & Radius $17.7$\,nm at $50$\,mM\\[2pt]
Size ceiling, slower exchange & $\ell=10^{-4}$; $M_{\rm crit}=1.37\times10^{12}$ & Radius
$22.2\,\mu$m at $50$\,mM\\[2pt]
Non-enzymatic RNA copying \cite{duz} & $11\%$ mismatches overall & Specificity $s=8.1$\\[2pt]
Polymerase ribozyme \cite{tjhung} & $97\%$ correct in full-length products; $92\%$ in all
products & $s=32.3$ or $s=11.5$, according to the denominator\\
\bottomrule
\end{tabular}
\caption{The model's thresholds in laboratory units. Radii assume a sphere of uniform total
resident concentration $C$, $R=[3M/(4\pi N_{\!A}C)]^{1/3}$; since $M_{\rm crit}\propto\ell^{-3}$
at $\theta=\tfrac13$, the radius scales as $\ell^{-1}$. The first four rows are unit conversions
of model parameters, not measurements.}
\label{tab:scales}
\end{table}

Three observations follow. First, the thermodynamic cost of driving the network is modest, a few
kJ per mole, and is not the binding constraint; the binding constraints are concentration and
copy number. Second, the size ceiling of an interfacially limited droplet is extremely sensitive
to the rate of bulk exchange, ranging from the size of a large protein complex to that of a cell
as $\ell$ varies over three orders of magnitude. Third, and most important for experiment, the
reported fidelities of template copying do not by themselves bear on takeover. They give a
specificity, and for the ribozyme the answer depends on whether incomplete products are counted.
In the non-enzymatic system $49\%$ of the extensions that follow a mismatch are themselves
mismatches \cite{duz}, so the assumption of independent errors made in writing $q=[s/(1+s)]^k$ is
itself in question. What Theorem~\ref{thm:takeover} requires in addition is the throughput
$\nu=v_T\tau_C/k$: total incorporation by a template lineage, measured on the same clock and in
the same pool as the doubling time of a competing compartment. No experiment known to us
reports the two together.

The measurements the theory calls for can be stated briefly. For a compartment with separate
phases, the decisive observation is the \emph{joint} inventory of both daughters at an actual
division, material carriers included, because Theorem~\ref{thm:local}(ii) shows that marginal
distributions cannot distinguish a hereditary system from one that fails half the time. For
selection, it is the yield of living offspring from parents in matched states, compared with a
neutral control of identical variation and, where populations are small, with attention to the
age of the residents. For templates, it is site accuracy, completion yield, total uptake and a
matched competitor's doubling time, reported together.

\section{Verification}\label{sec:verification}

The results of this paper rest on arguments of two kinds, and we have treated them differently.

The first kind consists of exact identities and inequalities: stoichiometry and cycle affinities;
detailed balance of the count process for every $k$, state, mobility exponent and perturbation;
the tangent inequality for $G$, the capacity criterion in both geometries for every word, the
washout bound and the Lyapunov derivative of Theorem~\ref{thm:capacity}; the dissipation identity
\eqref{eq:energy} for arbitrary $k$, the uniformity of reflection-invariant word laws, the
quadratic form for \eqref{eq:linear}, and the copy-number bounds including \eqref{eq:lower};
the contraction factors, the threshold \eqref{eq:ceiling} as an equivalence, the share-potential
bounds and the marginal-invisibility example for every $m$; the growth formula
\eqref{eq:growth}, the flip gain, the monotone coupling, the rank bounds $\tfrac58$ and
$\tfrac38$, the convergence, continuity, strict monotonicity, rational values and threshold of
the series \eqref{eq:invasion}; and conservation, monotone fixation, the critical specificity,
the integer law \eqref{eq:integer}, the bounds on either side of $\nu=1$ and the critical roots.
These are stated as 49 theorems in a single file of the Lean~4 proof assistant, \lean{Challenge.lean},
and proved in \lean{Solution.lean} against the Mathlib library \cite{mathlib}. The proofs use no
axioms beyond the three standard ones of Lean's classical logic (\lean{propext},
\lean{Classical.choice}, \lean{Quot.sound}) and compile with warnings treated as errors.
Appendix~G lists each declaration beside the step it supports.

The second kind consists of limit theorems for the stochastic process: the exponential
concentration of the count process about the rate equations over bounded times, the binomial
estimates at division and their iteration over a mission, the Gaussian limit and the escape from
the symmetric state, the changes of measure at criticality and for the loss of information, the
implicit-function continuation of perturbed rays, and the passage to the limits of large copy
number and long templates. These are \emph{not} formalized. The formal file does not define the
Markov process; it states the identities on which the limit arguments rest. Those arguments are
given in full in Appendices~A to~F by the conventional methods of the theory of density-dependent
jump processes \cite{kurtz}. A reader who wishes to check the paper should therefore read the
appendices for the probability and may rely on the proof assistant for the algebra.

The simulations are illustrations and tests, and no theorem depends on them. Where they were
used to look for an effect and did not find one, as with the first four-bit selection run, the
result is reported. All figures are generated by one script from archived output files.

\paragraph{Availability.} The \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/47604906116}{verified proof snapshot} uses Lean and Mathlib v4.35.0.
Appendix~G documents the original v4.30.0 build. The source repository and commit are\\
{\small\ProofRepository}\\
\RepoCommit.
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000017&version=1}{PALOMAR-2026-12-06-000017, v1}.

\paragraph{Use of AI tools.} The text was AI-generated. Tools used in developing the proofs,
Lean formalization, simulation code and manuscript included GPT 6.2 Astra, Fable 5.2 and
Gemini Neon. The author has checked and understands some of the work and takes responsibility
for its content. Lean checked the 49 formal statements. The probabilistic arguments in
Appendices~A to~F have not been independently checked or peer reviewed.

%% file: Appendices_Unified.tex
\clearpage
\appendix
\part*{Technical Appendix}

This appendix proves the five theorems of the main text. Appendix~\ref{app:count} fixes the count
process, verifies its equilibrium, and states the two probabilistic tools used throughout: an
exponential concentration lemma over a bounded time and the estimate for a fair split.
Appendices~\ref{app:shared} to~\ref{app:template} take Theorems 1 to 5 in order, and
Appendix~\ref{app:formal} records which steps have been checked by machine. The letters $C,c$
denote positive constants that may change from line to line and, unless stated otherwise, depend
only on $(b,h,\ell,p)$ and the margins.

\section{The count process, its equilibrium, and a concentration lemma}\label{app:count}

Slot $i\in\{1,\dots,k\}$ holds counts $(x_i,y_i)$ of $X_i,Y_i$; $n_i=x_i+y_i$, $n=\sum_in_i$, and
$d_i$ is the founder-aligned signed excess, that is $x_i-y_i$ once the founder's majority species
in each slot is called $X_i$. Throughout $h>1$, $\ell>0$, $H=(h+1)/2$, $J=(h-1)/2$. In the
\emph{shared ensemble} at pressure $D=kp$ the transitions involving $X_i$ have intensities
\begin{equation}\label{app:eq:rates}
 \underbrace{b\,x_i}_{x_i\to x_i+1},\quad
 \underbrace{D\,x_i(x_i-1)/n}_{x_i\to x_i-1},\quad
 \underbrace{h\,(n+1)/D}_{(x_i,y_i)\to(x_i+1,y_i+1)},\quad
 \underbrace{h\,D\,x_iy_i/n}_{(x_i,y_i)\to(x_i-1,y_i-1)},\quad
 \underbrace{\ell\,x_i}_{X_i\to Y_i},
\end{equation}
and symmetrically for $Y_i$. The factors $D/n$ and $(n+1)/D$ are the mean inverse volume and mean
volume of an ideal compartment of $n$ molecules at pressure $D$; their use away from equilibrium
is the constitutive assumption of the model. In the \emph{local ensemble} each slot is its own
phase and $(D,n)$ is replaced by $(p,n_i)$, so that an empty slot of a living compartment receives
pairs at rate $h/p$. In the \emph{sublinear ensemble} both directions of each local reaction
joining slot totals $n_i,n_i'$ are multiplied by $\max(n_i,n_i')^{-\theta}$, $0\le\theta\le1$.

The state $n=0$ is absorbing (the killed convention). A compartment divides at the first time
that $n\ge N=2kM$, when $n\le N+1$ if it was born below $N$; a newborn with $n\ge N$ divides at
once. Each molecule goes to one of two complementary sisters by an independent fair coin. A tag
chosen independently of the outcome follows one sister; an inspection examines both. A newborn
is \emph{ready} if $d_i/n_i\ge\rho$ and $d_i\ge\eta M$ in every slot, and a mission of $T$
inspected divisions fails if a division is missed or a sister is not ready.

With $P_i=Dn_i/n$ and $S_i=Dd_i/n$, whose slot means are $p$ and $\overline S$, the drift of the
shared ensemble is homogeneous of degree one up to corrections of relative order $1/M$, and reads
\begin{equation}\label{app:eq:fluid}
 F_i=bP_i+2h-HP_i^2+JS_i^2,\qquad g=\overline{F}/p,\qquad
 \dot P_i=F_i-gP_i,\qquad \dot S_i=(b-2\ell-P_i-g)\,S_i .
\end{equation}
Here overbars are slot averages and $g$ is the growth rate of the total count. Put
$a=Jp-2\ell-2h/p$, $\lambda=b-2\ell-p$, $g_0=\lambda-a$, $s^2=pa/J$ and $r_*=s/p$. For $a>0$ the
points $P_i=p$, $S_i=w_is$, $w\in\{\pm1\}^k$, are stationary with $g=\lambda$; the counts above
such a point form a \emph{polarized ray}.

\begin{lemma}[Finite-time concentration]\label{app:lem:conc}
Let $X^M$ be a jump Markov process with $2k$ coordinates and let $x(t)$, $0\le t\le t_1$, solve
$\dot x=\Phi(x)$ with $\Phi$ Lipschitz in the maximum norm on a tube of radius $u_0$ about the
path. Suppose that on the tube each coordinate jumps by at most $C_0/M$, the intensity of the
jumps moving a given coordinate is at most $C_0M$, and the drift of $X^M$ differs from $\Phi$ by
at most $C_0/M$. Then, for $C/M\le u\le u_0$ and $\|X^M(0)-x(0)\|_\infty\le cu$,
\[
 \Prob\Bigl(\sup\nolimits_{t\le t_1}\|X^M(t)-x(t)\|_\infty>u\Bigr)\le C\,k\,e^{-cMu^2},
\]
with $C,c$ depending only on $C_0$, $t_1$, $u_0$ and the Lipschitz constant. If a function with
bounded gradient crosses a level along $x$ at positive speed, then on the complementary event the
first hitting time of that level by $X^M$ and the state there are within $Cu$ of their fluid
values.
\end{lemma}

\begin{proof}
We compensate each coordinate, bound the martingale by an exponential supermartingale and close
with Gr\"onwall's inequality. Let $m_j$ be coordinate $j$ of $X^M$, stopped on leaving the tube,
minus its initial value and integrated drift. For $|v|\le1$ the exponential of $vMm_j$ minus the
compensator $\int\sum_\Delta q_\Delta\,\phi(vM\Delta_j)\,dt$, with jump intensities $q_\Delta$
and $\phi(w)=e^w-1-w\le Cw^2$ for bounded $w$, is a positive supermartingale, and the
compensator is at most $C_1Mv^2$. Stopping at the first deviation $u'$ with $v=u'/(2C_1)$ bounds
its probability by $\exp(-Mu'^2/(4C_1))$; take both signs and all coordinates. On the
complement Gr\"onwall's inequality bounds the distance by $e^{Ct_1}(cu+u'+C_0t_1/M)<u$ for
$u'=cu$ and $u\ge C/M$, so the tube is not left. A path within $u$ of a transverse fluid
crossing reaches the level between the times at which the fluid value is $Cu$ below and $Cu$
above it.
\end{proof}

The constants do not depend on $k$ when $C_0$ and the Lipschitz constant do not, as for
\eqref{app:eq:fluid} near a polarized ray, where slots interact only through averages. With the
tilt optimized over all deviations, a count martingale with bounded jumps and accumulated
variance $O(M)$ has tail $2\exp[-u^2/(C(M+u))]$ at an unscaled deviation $u$; this form too is
cited as Lemma~\ref{app:lem:conc}.

\begin{lemma}[Fair split and unfolding]\label{app:lem:split}
\textup{(i)} Given a stopped parent with at most $C_0M$ molecules of each species, the scaled
counts of both sisters are within $u$ of half the parental ones except with probability
$4k\exp(-2Mu^2/C_0)$. \textup{(ii)} In the shared ensemble multiply the tagged counts by $2^j$
after the $j$th division. Through a fixed number of divisions the unfolded process obeys the
conclusion of Lemma~\ref{app:lem:conc} relative to the uncut fluid path, and this comparison,
stopped at a bounded time or a fixed division, needs no transverse crossing.
\end{lemma}

\begin{proof}
(i) is Hoeffding's inequality for each of the $2k$ binomial allotments; the other sister
receives the complementary draws, so its error is opposite. (ii) By homogeneity the same drift
acts on the unfolded counts, with jumps and corrections multiplied by at most $2^j$; at a
division the unfolded fluid path is continuous and the process jumps by the centred allotment
error of (i), which is added to the martingale error in the Gr\"onwall step.
\end{proof}

\begin{proposition}[Cycles, detailed balance, and the role of volume]\label{app:prop:balance}
\textup{(i)} With unit mass for $F,W,X_i,Y_i$ every reaction conserves mass. Firings restore both
residents of a slot exactly when $F+X_i\to2X_i$, $F+Y_i\to2Y_i$, $X_i+Y_i\to2W$, $X_i\to Y_i$
fire net $(c+d,c-d,c,d)$ times; such a cycle turns $2c$ units of fuel into waste and its product
of forward-to-reverse flux ratios is $b^{2c}$. \textup{(ii)} At $b=1$ every chemical edge of the
shared ensemble is in detailed balance for the weights $n!\,D^{-n}/\prod_ix_i!\,y_i!$, summable
when $p>2$. \textup{(iii)} At $b=1$ every chemical edge of the local ensemble is in detailed
balance for $\prod_in_i!\,p^{-n_i}/(x_i!\,y_i!)$, for every mobility exponent $\theta$ and every
factor $1+e_i$ common to both directions of a reaction. \textup{(iv)} If instead the volume is a
prescribed function $V$ of the total count in mass-action rates, the circuit \emph{birth of $X$,
birth of $Y$, loss of a pair} from total $n$ has rate ratio $b^2\,V(n+1)/V(n)$, and is balanced
at $b=1$ only if $V(n+1)=V(n)$.
\end{proposition}

\begin{proof}
(i) After $(\alpha,\beta,c,d)$ firings the net change of $(F,W,X_i,Y_i)$ is
$(-\alpha-\beta,2c,\alpha-c-d,\beta-c+d)$. With resident activities $x,y$ the four affinities
are $\log b-\log x$, $\log b-\log y$, $\log x+\log y$, $\log x-\log y$; weighted by
$(c+d,c-d,c,d)$ they sum to $2c\log b$. (ii) A unit addition to $x_i$ multiplies the weight by
$(n+1)/[D(x_i+1)]$ and a pair addition by $(n+1)(n+2)/[D^2(x_i+1)(y_i+1)]$; times the reverse
rates at the target state these give the forward rates $x_i$ and $h(n+1)/D$, and for exchange
the factorials cancel. The weights of total $n$ sum to $(2/p)^n$. (iii) The same ratios hold
slot by slot, and a common factor cancels. (iv) The forward rates are $bx$, $by$,
$h(x+1)(y+1)/V(n+2)$, the reverse ones $hV(n)$, $(y+1)y/V(n+2)$, $(x+1)x/V(n+1)$.
\end{proof}

These balances concern the chemical edges before killing and division, which only delete edges.

\section{Capacity, shared-volume return and criticality}\label{app:shared}

For one slot in a fixed volume with resident concentration $p$, signed concentration $d$ and
$r=d/p$, the rate equations $d'=d(b-2\ell-p)$, $p'=bp-Hp^2+Jd^2+2h$ give
$(\log|r|)'=G(p,r)=-2\ell-2h/p+Jp(1-r^2)$. For $0<\rho<1$ the quadratic $G(p,\rho)=0$ has the
single positive root $\prho=2\{\ell+\sqrt{\ell^2+h(h-1)(1-\rho^2)}\}/\{(h-1)(1-\rho^2)\}$, and
$G(q,\rho)\ge0$ exactly when $q\ge\prho$.

\begin{proposition}[Concentration capacity]\label{app:prop:capacity}
\textup{(i)} A stationary state of $k$ slots at a common feed, with total concentration at most
$D$ and founder-aligned contrast at least $\rho$ in every slot, exists if and only if
$D\ge k\prho$, for each of the $2^k$ words; with separate local volumes it exists if and only if
each local concentration may reach $\prho$. \textup{(ii)} If $D<k\prho$, $\sum_ip_i(t)\le D$ on
$[0,T]$ and every slot keeps $\rho\le r_i\le1$ there, then $T\le\log(1/\rho)/[-G(D/k,\rho)]$.
\end{proposition}

\begin{proof}
The proof rests on concavity of $G$ in $p$, in the explicit form
\begin{equation}\label{app:eq:tangent}
 G(q,\rho)+\partial_pG(q,\rho)\,(p-q)-G(p,r)=2h\,(p-q)^2/(p\,q^2)+Jp\,(r^2-\rho^2)\qquad(p,q>0).
\end{equation}
For $|r|\ge\rho$ the right side is nonnegative. Taking $q=D/k$ and averaging over slots, with
$\partial_pG>0$ and mean concentration at most $D/k$, the mean of $G(p_i,r_i)$ is at most
$G(D/k,\rho)$. At a stationary state every $G(p_i,r_i)$ vanishes, so $D\ge k\prho$; likewise
$G(p_i,\rho)\ge G(p_i,r_i)=0$ gives $p_i\ge\prho$. Conversely $p_i=\prho$, $r_i=\pm\rho$,
$b=\prho+2\ell$ annul the signed drift and, as $G=d'/d-p'/p=0$, the concentration drift. For
(ii), the mean of $\log r_i$ starts at most at $0$, ends at least at $\log\rho$ and has
derivative at most $G(D/k,\rho)<0$.
\end{proof}

\begin{lemma}[Single-slot Lyapunov function]\label{app:lem:lyap}
Let $B=b-2\ell>0$, let $Z>0$ satisfy $JZ=HB^2-bB-2h$, and $u=d^2$. Then
$V=\tfrac12(p-B)^2+\tfrac J2\{u-Z-Z\log(u/Z)\}$ has $V'=-[H(p+B)-b](p-B)^2$ with a positive
bracket, and $(p,u)=(B,Z)$ attracts each open sign sector.
\end{lemma}

\begin{proof}
By the definition of $Z$, $p'=(p-B)\{b-H(p+B)\}+J(u-Z)$, while $u'=2u(B-p)$; in
$V'=(p-B)p'+J(u-Z)(B-p)$ the terms $\pm J(p-B)(u-Z)$ cancel. $Z>0$ gives $JB>2\ell$, hence
$H(p+B)-b\ge JB-2\ell>0$. Sublevel sets are compact in the open sector, on $p=B$ invariance
forces $u=Z$, and LaSalle's principle applies.
\end{proof}

\begin{proposition}[Inheritance in a shared volume]\label{app:prop:return}
Let $a,\lambda>0$ and $0<\rho<r_*$. There are $\eta>0$ and $C,c$ independent of $k,M,T$ and the
word such that a mission of $T$ inspected divisions from the fully signed founder, or from a
newborn of the neighbourhood constructed below, fails with probability at most $CkTe^{-cM}$.
\end{proposition}

\begin{proof}
The linearized flow contracts every slot at a rate independent of $k$, which yields clearance
before the earliest division; Lemmas~\ref{app:lem:conc} and~\ref{app:lem:split} pass it to both
sisters. With signs aligned to $+$, put $U_i=P_i-p$, $\mu=\overline S-s$,
$V_i=\sqrt J(S_i-\overline S)$, $q=\sqrt Js$, $L=hp-2\ell>0$. Linearizing \eqref{app:eq:fluid},
$\delta g=2Js\mu/p$, so $\dot\mu=-(2Js^2/p)\mu$ and
\[
 \begin{pmatrix}\dot U_i\\ \dot V_i\end{pmatrix}
 =\mathbf A\begin{pmatrix}U_i\\ V_i\end{pmatrix},\quad
 \mathbf A=\begin{pmatrix}-L&2q\\-q&0\end{pmatrix},\quad
 \mathbf Q=\begin{pmatrix}3q^2&-Lq\\-Lq&6q^2+L^2\end{pmatrix},\quad
 \mathbf A^{\!\top}\mathbf Q+\mathbf Q\mathbf A=-4Lq^2I,
\]
with $\det\mathbf Q=18q^4+2L^2q^2>0$. The remainder of $g-\lambda$ is the average of
$-HU_i^2+J(S_i-s)^2$ over $p$, and all other nonlinear terms are bounded products or averages.
Hence the maximum $E$ of $|\mu|$ and the $\mathbf Q$-norms of the pairs satisfies
$D^+E\le-\kappa E+CE^2$ uniformly in $k$, and $E(t)\le E(0)e^{-\kappa t/2}$ on a small ball.
Intersect the ball with a small interval of total size about $kM$, with contrast above $\rho$
and signed counts above $\eta M$ to spare. There $g$ is near $\lambda>0$, so the ideal doubling
time lies between positive bounds and the state has moved strictly inward at the crossing. The hypotheses of Lemma~\ref{app:lem:conc} hold uniformly in $k$, the scaled slot counts
depending on the global size only through $n/(kM)$. That lemma, up to the transverse crossing of
$n=N$, and Lemma~\ref{app:lem:split}(i) put both sisters in the original neighbourhood except
with probability $Cke^{-cM}$, and successive conditioning gives $CkTe^{-cM}$. For the fully
signed founder all $P_i=p$, the common contrast decreases to $r_*$ and $g\ge\lambda$ is bounded,
so the ball is entered after boundedly many ideal doublings, by
Lemma~\ref{app:lem:split}(ii).
\end{proof}

\begin{proposition}[Lower bound]\label{app:prop:lower}
For any parameters, if a mission of $T$ divisions succeeds with probability at least $1-\delta$,
$0<\delta\le\tfrac12$, then $2M\ge\log_2\{kT/(-\log(1-\delta))\}-1/k$.
\end{proposition}

\begin{proof}
A ready sister has a molecule in every slot. Given parental slot totals $n_i$ this has
probability $\prod_i(1-2^{-n_i})\le\exp(-k2^{-n/k})\le\exp(-k2^{-2M-1/k})$, by convexity and
$n\le2kM+1$; a missed division already fails. Multiplying conditional bounds over $T$ divisions,
without any independence, gives success at most $\exp(-kT2^{-2M-1/k})$.
\end{proof}

\begin{proposition}[Criticality]\label{app:prop:critical}
Fix $k$ and positive margins, and let $a\le0$ or $\lambda\le0$. From the fully signed founder
either failure at some fixed division has probability tending to one, or for some fixed $j_0$ the
probability $F_M$ of failure before the $j_0$th division satisfies $M^{-1}\log F_M\to0$.
\end{proposition}

\begin{proof}
Unfold divisions and use founder units. All slots are equal, the signed amount is
$e^{\lambda t}$, the contrast obeys $r'=r(a-Jpr^2)$, $r(0)=1$, and the unfolded mass
$m=e^{\lambda t}/r$ has logarithmic derivative $g_0+Jpr^2$. If $a>0$ then $r\downarrow r_*$ and,
as $\lambda\le0$, $m$ is bounded; if $a\le0$ then $r\to0$. If $m$ is unbounded, its logarithmic
derivative decreases and stays positive, every level is crossed transversally, and at a late
fixed doubling the contrast is below the margin; Lemma~\ref{app:lem:conc} gives failure with
probability tending to one.

Otherwise $m\le\bar m$ for all time and a threshold may be met tangentially, so we change the
measure. Fix $j_0$ with $2^{j_0}>\bar m+1$ and $\epsilon>0$, and let $\widetilde{\Prob}$ be the
law with $b$ replaced by $b-\epsilon$. By homogeneity its fluid path is the original one times
$e^{-\epsilon t}$: it stays clear of the level $2^{j_0}$ and is at most $\epsilon/4$ at
$t_1=\epsilon^{-1}\log(4\bar m/\epsilon)$. Stop at $t_1$, at death, at size at most
$\epsilon kM$, or at the $j_0$th division. For fixed $k,j_0,t_1$ the quadratic quotients in the
rates extend to zero as Lipschitz functions, so by Lemma~\ref{app:lem:split}(ii) the event
$\mathcal D$ that the small set or death is reached by $t_1$, before the $j_0$th division, has
$\widetilde{\Prob}(\mathcal D)\to1$. Only birth intensities differ and the split kernels cancel,
so
\[
 \mathrm{Ent}\bigl(\widetilde{\Prob}\,\big\|\,\Prob\bigr)
 =\widetilde{\E}\int_0^{\tau}n(t)\bigl\{(b-\epsilon)\log(1-\epsilon/b)+\epsilon\bigr\}\,dt
 \le (N+1)\,t_1\,\epsilon^2/b ,
\]
and Jensen's inequality on $\mathcal D$ and its complement gives
$-\log\Prob(\mathcal D)\le\{\mathrm{Ent}+\log2\}/\widetilde{\Prob}(\mathcal D)$. From size at
most $\epsilon kM$, death before a further division has probability at least
$ce^{-C\epsilon kM}$, since at fixed $k$ a most abundant species has a downward rate at least
$cn$ out of a total at most $Cn$ and every bounded state has a finite path to zero. Hence
$\limsup_M(-M^{-1}\log F_M)\le C\epsilon\{\log(4\bar m/\epsilon)+1\}$, and $\epsilon\to0$.
\end{proof}

Propositions~\ref{app:prop:return} to~\ref{app:prop:critical} give the equivalence and the order
$\Theta(\log(kT/\delta))$ in Theorem~2.

\emph{Explicit constants.} At $(h,\ell,p,b)=(3,\tfrac18,4,5)$, where $J=1$, $s=q=3$, $L=47/4$,
$\lambda=3/4$, this proof gives $1000\,kTe^{-cM}$ with $\rho=\eta=\tfrac12$, $c=d_*^4$,
$d_*=\exp(-10^{34})$: one uses the ball $E\le10^{-6}$, on which $E(t)\le E(0)e^{-0.8t}$ and
$0.7<g<0.8$, and a single tube through the $32$ divisions that the founder, with
$r^{-2}=16/9-(7/9)e^{-4.5t}$, needs to enter it. These numbers prove finiteness and nothing
more.

\section{Emergence from a symmetric founder}\label{app:emergence}

Here $a,\lambda>0$ and $k$ is fixed. Since $S_i=0$ is invariant for \eqref{app:eq:fluid}, the
symmetric point is left only through noise, and Lemma~\ref{app:lem:conc} alone does not track a
repelling state for a time of order $\log M$.

\begin{proposition}[Geometric-mean energy and global convergence]\label{app:prop:global}
In an open sign orthant let $\gm=(\prod_i|S_i|)^{1/k}$, $A_i=(P_i-p)/\gm$, $V_i=|S_i|/\gm$ and
$\mathcal E=\tfrac12\overline{A^2}+\tfrac J2\overline{V^2}$. Along \eqref{app:eq:fluid},
\[
 \dot\gm/\gm=\lambda-g,\qquad
 \dot{\mathcal E}=-\overline{(HP_i+Jp-2\ell)\,A_i^2},\qquad HP_i+Jp-2\ell\ge a+2h/p>0 .
\]
Every solution in the open orthant converges to its polarized point, and from a compact subset
of the open orthants the entrance time into a neighbourhood of these points is bounded.
\end{proposition}

\begin{proof}
Averaging $\dot S_i/S_i$ gives $\dot\gm/\gm=\lambda-g$ and $\dot V_i=-\gm A_iV_i$. Subtracting
the mean of the $P$ equations and dividing by $\gm$,
$\dot A_i=-(HP_i+Jp-2\ell)A_i+c(t)+J\gm V_i^2$ with $c(t)$ common to all slots. In
$\dot{\mathcal E}$ the common term drops because $\overline A=0$, and the terms
$\pm J\gm\overline{AV^2}$ cancel. On a sublevel set the $A_i,V_i$ are bounded and the $V_i$, of
product one, are bounded below. Moreover $\gm\le p$ and
$\dot\gm/\gm=a+\gm^2(H\overline{A^2}-J\overline{V^2})/p$ is positive for small $\gm$, so the
orbit has compact closure in the open orthant. Where $\dot{\mathcal E}=0$ all $A_i=0$,
invariance forces $V_i=1$, and $\dot\gm=\gm(a-J\gm^2/p)$ has only the orbit $\gm=s$ bounded
above and away from zero for all time. LaSalle's principle, local stability
(Proposition~\ref{app:prop:return}) and a finite cover complete the proof.
\end{proof}

Over that bounded time $g$ has either sign but is bounded, so boundedly many divisions occur and
Lemma~\ref{app:lem:split}(ii) carries the conclusion to the count process.

\begin{lemma}[Gaussian startup]\label{app:lem:gauss}
Let $g_0>0$ and $\beta_0=2^{a/g_0}$. For each fixed $j$, $\sqrt M\,S$ at the $j$th newborn of the
symmetric founder converges in law to $Y_j$, where $Y_0=0$, $Y_{j+1}=\beta_0Y_j+\Xi_{j+1}$ and
the $\Xi_j$ are independent centred Gaussian vectors with a common positive definite covariance;
density displacements and the mass error are $O(M^{-1/2})$ in probability.
\end{lemma}

\begin{proof}
This is the finite-time law of large numbers and central limit theorem for density-dependent
jump processes (Kurtz's theorem), restarted at each birth: with the process written through unit
Poisson processes run at the integrated rates, the compensators converge to their fluid
integrals, the centred Poisson processes over $\sqrt M$ to Brownian motions, and Gr\"onwall's
inequality gives the linear variational equation. On the ridge a division lasts $(\log2)/g_0$
and $\dot S_i=aS_i$ to first order, whence $\beta_0$; the signed coordinates have zero
derivative in the mass and the $P_i$, and the $O(M^{-1/2})$ shift of the transverse hitting time
has no first-order signed effect because the signed velocity vanishes. Each allotment adds
independent Gaussian noise of positive variance in every slot.
\end{proof}

\begin{proposition}[Emergence]\label{app:prop:emergence}
Fix $\varepsilon>0$. For all large even $M$ the tagged lineage of the founder $x_i=y_i=M/2$
enters a neighbourhood of Proposition~\ref{app:prop:return} within $C_{k,\varepsilon}\log M$
divisions with probability at least $1-\varepsilon$; conditionally on this the word is exactly
uniform; and failure including $T$ later two-sister inspections has probability at most
$\varepsilon+CkTe^{-cM}$.
\end{proposition}

\begin{proof}
Let first $g_0>0$. A fixed block of divisions makes every signed coordinate large compared with
one division's noise; thereafter the instability is followed with tracking errors that grow
linearly in the number of divisions, so that their probabilities are summable.

\emph{Budget and startup.} Near the ridge one division multiplies $|S_i|$, in the fluid, by a
factor in $[\beta,\beta_+]$ with $1<\beta<\beta_0<\beta_+$, and by
Lemmas~\ref{app:lem:conc} and~\ref{app:lem:split} the division-to-division errors have tail
$Cke^{-cMu^2}$. Choose $m_0$ with $\sum_{j\ge0}Ck\,e^{-c(m_0+j)^2}<\varepsilon/4$; outside this
event the errors at division $j$ are at most $e_j=(m_0+j)/\sqrt M$. Choose $\beta'\in(1,\beta)$
and $\Lambda_1$ with $(m_0+j)/(\Lambda_1\beta'^j)<\beta-\beta'$ for all $j$. By
Lemma~\ref{app:lem:gauss}, $\beta_0^{-j}Y_j$ has a nondegenerate Gaussian limit, so for a
suitable fixed $j_0$ and large $M$ all $\sqrt M|S_i|$ lie in a compact interval
$[\Lambda_1,\Lambda_2]$ at division $j_0$ with probability at least $1-\varepsilon/3$.

\emph{Escape.} Stop when $\max_i|S_i|$ reaches a small fixed $\epsilon_0$. By induction every
$|S_i|$ grows by at least $\beta'$ per division and keeps its sign, so the exit takes
$O(\log M)$ divisions. For $\psi=\log(\max_iP_i/\min_iP_i)$ the density equations give
$D^+\psi\le-c\psi+C\max_iS_i^2$, hence $\psi_{j+1}\le\chi\psi_j+C\max_iS_{i,j}^2+Ce_j$ with
$\chi<1$. The squared maxima sum, backwards from the last, to at most $C\epsilon_0^2$, and
$\sum_je_j=o(1)$; so $\sum_j\psi_j=O(\epsilon_0^2)+o(1)$ and the state stays in the chart. The
logarithmic ratios of the signed magnitudes change by integrals of $P_l-P_i$, bounded by the
same sum, plus errors summing to at most $C\sum_j(m_0+j)/(\Lambda_1\beta'^j)$. Hence every exit
magnitude is at least a fixed multiple of $\epsilon_0$, the exit states lie in a compact subset
of the open orthants, and Proposition~\ref{app:prop:global} gives entrance into a strictly
smaller neighbourhood, which leaves clearance.

\emph{The case $g_0\le0$.} The symmetric mass $e^{g_0t}$ does not grow, so we use unit
intervals of physical time without division. Exchange alone gives the signed innovations
positive definite covariance. In signed-density units the noise covariance per unit time at
time $t'$ is a constant matrix times $e^{-g_0t'}$, jump sizes being inverse to the mass and
rates proportional to it; propagated to $t_*$ it is a constant matrix times
$e^{2at_*}\int_0^{t_*}e^{-(2a+g_0)t'}dt'$. Because $2a+g_0=a+\lambda>0$, for $t_*$ and then $M$
large all normalized signed coordinates exceed $\Lambda_1$ with bounded ratios, at a count per
slot $m_*$ still of order $M$. Choose $\omega>\max(0,-g_0)$ and $\alpha<a$ with
$0<\omega<2\alpha$. A unit interval near the ridge multiplies each signed magnitude by at least
$e^\alpha$ and the mass by at least $e^{-\omega}$, with relative errors at step $j$ at most
$e_j=C(m_0+j)e^{\omega j/2}/\sqrt{m_*}$ outside a summable probability. Inductively the least
signed magnitude is at least $\Lambda_1e^{\alpha j}/\sqrt{m_*}$, the maximum reaches
$\epsilon_0$ by $j\le(\log m_*)/(2\alpha)+O(1)$, $\sum_je_j=o(1)$, and the count per slot stays
above a constant times $m_*^{1-\omega/(2\alpha)}$. The spread estimate applies as before, and
no division occurs prematurely because $g-g_0=(-H\overline{(P-p)^2}+J\overline{S^2})/p$ adds at
most $C\epsilon_0^2+o(1)$ to the logarithm of the mass. After capture the stable ray is
followed through uncut doubling levels, with error $\sum_jCk\exp(-c2^jm_{\min})=o(1)$.

\emph{Uniformity and retention.} The sign reflections of the slots act transitively on words
and preserve the rates, the stopping rule and the partition, and a reflection-invariant mass on
words gives each the fraction $2^{-k}$. The strong Markov property at entrance and
Proposition~\ref{app:prop:return} give the last bound.
\end{proof}

\begin{proposition}[Small seeds]\label{app:prop:seed}
Under the killed convention at $(h,\ell,p,b)=(3,\tfrac18,4,5)$, a founder consisting of one
unlike pair is killed by its first event with probability $6k/(6k+12.5)$, that is $24/49$ for
$k=2$ and $48/73$ for $k=4$, for every $M$. When the polarized point is growing, at fixed $k$ a
living pair reaches a return neighbourhood with probability bounded below for all large $M$.
\end{proposition}

\begin{proof}
With $x_i=y_i=1$, $n=2$, the rates \eqref{app:eq:rates} are $6k$ for loss of the pair, $10$ for
births, $9/4$ for pair input over all slots and $1/4$ for exchange. For the lower bound, a
finite path of positive probability reaches a fixed composition of total $n_*$ strictly inside
the polarized tube. From there observe the process at successive doublings of its size, without
division: between levels the normalized flow contracts and crosses transversally, and
Lemma~\ref{app:lem:conc} at scale $2^jn_*$ costs $Ck\exp(-c2^jn_*)$. Choosing $n_*$ so that
these sum to less than $\tfrac12$, and including the partition at maturity, gives a bound
independent of $M$.
\end{proof}

\section{Bounded-density phases}\label{app:local}

Each slot is now its own phase at pressure $p$, so the global resident concentration is $p$ for
every $k$.

\begin{proposition}[Linear copy cost at $\theta=0$]\label{app:prop:linear}
The local generator satisfies $\mathcal Ld_i=\lambda d_i+p\,d_i/n_i$, the ratio being zero in an
empty slot. For fixed $k\ge2$, $a,\lambda>0$, $\rho<r_*$, small $\eta$ and a fixed confidence,
keeping both sisters ready through $T$ inspected divisions requires $M\ge cT$ and is achieved
for $M\ge CT$, with constants that may depend on $k$.
\end{proposition}

\begin{proof}
Births contribute $bd_i$, exchange $-2\ell d_i$ and unit losses
$-p\{x_i(x_i-1)-y_i(y_i-1)\}/n_i=-pd_i+pd_i/n_i$. The common factor $e^{\lambda t}$ therefore
cancels from the relative share of two slots, leaving a walk with steps of mean $O(1/M)$ and
variance of exact order $1/M$.

\emph{One division.} Let $d_1,d_2\ge\eta M$ at birth and $e^{\lambda t_1}\eta M>2N$. Up to
$t_1$ or the division time $\tau$, $e^{-\lambda t}d_i(t)-d_i(0)$ is a martingale plus a drift of
size at most $pt_1$, with tail $2\exp[-u^2/(C(M+u))]$ by Lemma~\ref{app:lem:conc}; death or no
division by $t_1$ has probability $O(e^{-cM})$. In the tagged sister $2e^{-\lambda\tau}d_i$ has
centred split noise of variance $e^{-2\lambda\tau}n_i$, uncorrelated across slots. The share
$\varphi=d_1/(d_1+d_2)$, suitably extended to non-ready states, has gradient $O(1/M)$ and
Hessian $O(1/M^2)$, so $|\E\Delta\varphi|\le C/M$, $c/M\le\E(\Delta\varphi)^2\le C/M$ and
$\E|\Delta\varphi|^3\le CM^{-3/2}$; the lower bound comes from the fresh split noise alone,
which earlier chemistry cannot cancel.

\emph{Necessity.} For $\kappa_0>2C/c$ the conditional mean increment of $e^{\kappa_0\varphi}$,
relative to its value, is at least $(-\kappa_0C+\kappa_0^2c/2)/M-O(M^{-3/2})$ while the margins
hold. As $\varphi$ is bounded, the expected number of divisions before a margin is lost is
$O(M)$, with a geometric tail by Markov's inequality on successive blocks.

\emph{Sufficiency.} Take newborns of size in $[N/3,2N/3]$ with $r_i\ge\rho$ and signed shares
$d_i/\sum_jd_j\ge1/(2k)$. The next division occurs between fixed positive times, the local fluid
contrast obeys $r_i'=r_i(a-Jpr_i^2)$ and gains clearance above $\rho$, and
Lemmas~\ref{app:lem:conc} and~\ref{app:lem:split} keep the contrast floors and the size interval
in both sisters except with probability $Ce^{-cM}$. Each tagged share has drift and variance at
most $C/M$ per division, so for $T\le c_0M$ Doob's maximal inequality bounds the probability of
leaving the initial shares $1/k$ by $O(T/M)$. The total failure is at most $CT/M+CTe^{-cM}$.
\end{proof}

\begin{proposition}[Information erasure]\label{app:prop:erasure}
Fix $k\ge2$, $\lambda>0$, $c>0$. In the local ensemble the channel from the word of the fully
signed founder to the complete tagged count vector at depth $\lceil e^{cM}\rceil$, death
included as a symbol, has capacity $o(1)$ bits.
\end{proposition}

\begin{proof}[Outline of proof]
It suffices that the laws from two founders differing by the reflection of one slot $i$ merge
in total variation, since $k$ reflections connect any two words. Call a newborn \emph{low} if it
is dead or $|d_i|\le\epsilon M$. \emph{(a) A low state is visited within a fixed block at small exponential cost.} At most
$\lceil\epsilon M\rceil$ unit increments bring another slot $j$ to $|d_j|\ge\epsilon M$ with
probability $\exp[-M\,O_k(\epsilon\log(1/\epsilon))-o(M)]$. Then compare the next $j_1$
divisions with the law in which the tagged allotments of slot $i$ have probability
$\tfrac12-\beta$: the ratio of the two signed amounts is multiplied by $1-2\beta$ per division,
and a fixed $j_1=O_k(1+\beta^{-1}\log(1/\epsilon))$ makes slot $i$ low with probability tending
to one. The split history has relative entropy at most $4\beta^2(N+1)j_1$ with respect to the
fair law, and the Jensen inequality of Proposition~\ref{app:prop:critical} transfers the visit
at cost $M\,O_k((\epsilon+\beta)\log(1/\epsilon))+o(M)$ in negative log probability.
\emph{(b) At a low state the transition laws from the state and its reflection overlap} by at
least $\exp[-M\,O_k(\epsilon\log(1/\epsilon))]$, through $d\le\epsilon M$ exchange steps or, at
an immediate division, the allotment of all $d$ unmatched molecules to the other sister. \emph{(c) Contraction.} Let $\mathcal K$ be the kernel of tagged newborn counts and $\mu$ a
signed measure antisymmetric under the reflection. Stopping at the first low visit, a
reflection-invariant time, and pairing reflected states gives, for every $\varkappa>0$, a fixed
$j_2$ with $\|\mu\mathcal K^{j_2}\|_1\le(1-e^{-\varkappa M})\|\mu\|_1$, once $\epsilon$ and then
$\beta$ are small; iterate with $\varkappa<c$. Finally, for the terminal laws $\mathcal K_w$,
$\Sigma=\sum_y\max_w\mathcal K_w(y)\to1$, and each $\mathcal K_w$ has divergence at most
$\log_2\Sigma$ from $\max_w\mathcal K_w/\Sigma$, which bounds the capacity for every prior.
\end{proof}

\begin{proposition}[Inherited domains]\label{app:prop:domains}
Let every local volume grow from $v$ to $2v$ at a common predictable rate
$g(t)\in[g_{\min},g_{\max}]$, $g_{\min}>0$, and let each sister inherit volume $v$ in every slot.
If the polarized equilibrium of Lemma~\ref{app:lem:lyap} exists strictly at feed $b-g_{\max}$,
prepared newborns fail $T$ inspected divisions with probability at most $CkTe^{-cv}$.
\end{proposition}

\begin{proof}
In the concentration and absolute contrast $(p,r)$ of a slot the drifts are
$f=p(b-g-Hp+Jpr^2)+2h$ and $rG(p,r)$. At the equilibrium $(p_-,r_0)$ for a slightly lower feed,
$G=0$ and $f>0$ at the worst dilution; lowering $r_0$ to $r_-$ makes both positive. As $f$
increases in $r$ and $G$ in $p$, the lower faces of $[p_-,p_+]\times[r_-,1]$ point inward, as
do $r=1$ and, for large $p_+$, the face $p=p_+$, where $f\le bp-p^2+2h$. This gives clearance by
the earliest doubling time $(\log2)/g_{\max}$. The count drift differs by $O(1/v)$ from the
field at the realized volume, and Lemmas~\ref{app:lem:conc} and~\ref{app:lem:split}(i) with
conditional iteration give the bound. An empty slot gives the matching logarithmic lower
order.
\end{proof}

Whether both sisters do inherit the material can be tested. Let independently allotted material
sites carry additive measurements, and let readiness consist of $R$ linear lower bounds per
sister. In a row with site contributions $\alpha_j$, threshold $\vartheta$ and parental slack
$t=\sum_j\alpha_j-2\vartheta$, both sisters pass exactly when
$|\sum_j\alpha_j\varepsilon_j|\le t$ for the fair signs $\varepsilon_j$. Let $B_m$ be the sum of
the $m$ largest $|\alpha_j|$ and $E_m$ the event of a missed division or a row with $t<B_m$.

\begin{proposition}[Linear-row criterion]\label{app:prop:rows}
If every row has at most $A_0M$ nonzero sites, then
\[
 2^{-m-1}\,\Prob(E_m)\le\Prob(\textup{joint failure})\le\Prob(E_m)+2R\,e^{-m^2/(2A_0M)} .
\]
For $\log R=o(M)$ the one-division failure has a positive exponential rate if and only if
$\Prob(E_{\lceil\alpha M\rceil})$ has one for some $\alpha>0$.
\end{proposition}

\begin{proof}
If $t<B_m$ in a row selected from the parental state, aligning the signs of its $m$ largest
sites, with a nonnegative remainder, has probability at least $2^{-m-1}$ and fails the row. If
$t\ge B_m$, clip the coefficients at the $m$th largest magnitude $\alpha_*$; a failed positive
tail needs the clipped sum above $m\alpha_*$, of probability at most $e^{-m^2/(2A_0M)}$ by
$\cosh w\le e^{w^2/2}$. Double for the other tail and sum over rows. For the consequence take
$\alpha\log2$ below the assumed exponent.
\end{proof}

Marginal laws cannot replace the joint law here. Give $m$ ordinary sites volume, count and
signed excess $(4,4,2)$ and two large sites volumes and counts $8m,4m$, with signed excesses
$(4m,2m)$ or, reversed, $(2m,4m)$. The two-sister laws of volume, of count and of signed excess
each agree in the two assignments. Require positive count and contrast at least $2/5$. In the
first assignment only an empty sister fails, with probability $2^{-(m+1)}$; in the second,
separating the large sites also fails, since $(2m+2j)/(8m+4j)<2/5$ for $j\le m$, and the
probability is $\tfrac12+2^{-(m+1)}$.

\begin{lemma}[Share potential]\label{app:lem:share}
Let $U(w)=\sum_iw_i/(1+kw_i)$ on nonnegative shares. If $|\zeta_i|\le w_i$,
\[
 U(w)-\tfrac12\{U(w+\zeta)+U(w-\zeta)\}
 =\sum\nolimits_i k\,\zeta_i^2\big/\{(1+kw_i)(1+k(w_i+\zeta_i))(1+k(w_i-\zeta_i))\}\ge0 ,
\]
and $U(w')-U(w)\le\sum_i\max(w'_i-w_i,0)$.
\end{lemma}

\begin{proof}
Both are computations with $w\mapsto w/(1+kw)$, whose derivative $(1+kw)^{-2}$ lies in $(0,1]$.
\end{proof}

Summed over tagged divisions, the mean split loss is thus at most the initial potential plus
the mean restoration up to exit from the ready set.

\begin{proposition}[Sublinear return]\label{app:prop:sub}
Let $0<\theta\le1$, $a,\lambda>0$, with the mobility on all channels, $u_i=n_i/M$,
$r_i=d_i/n_i$ and time in units of $M^\theta$. On tubes with $u_i$ bounded below the fluid
equations are
\begin{equation}\label{app:eq:sub}
 \dot u_i=u_i^{1-\theta}\,(g_0+Jpr_i^2),\qquad \dot r_i=u_i^{-\theta}\,r_i\,(a-Jpr_i^2).
\end{equation}
\textup{(i)} On the ray $r_i=w_ir_*$, $u_i^\theta$ grows at the common rate $\theta\lambda$; the
growth-and-division map at the balanced newborn multiplies centred sizes by $2^{-\theta}$ and
contrast deviations by $2^{-2a/\lambda}$, is block triangular, and contracts strictly in a
weighted maximum norm, uniformly in $k$. \textup{(ii)} Prepared newborns fail $T$ two-sister
inspections with probability at most $CkTe^{-cM}$, with constants depending on $\theta$; the
bound of Proposition~\ref{app:prop:lower} holds; and the physical doubling time is of order
$M^\theta$.
\end{proposition}

\begin{proof}
On the ray $g_0+Jpr_*^2=\lambda$, so $u_i(t)^\theta=u_i(0)^\theta+\theta\lambda t$. A slot of
relative size $u$ in a compartment whose mean slot doubles is mapped to
$(u^\theta+2^\theta-1)^{1/\theta}/2$, of derivative $2^{-\theta}$ at $u=1$; the crossing-time
correction subtracts only a mean. Linearizing the contrast equation,
$\delta\dot r=-2au^{-\theta}\delta r$ and $\int u^{-\theta}dt=(\log2)/\lambda$ over a doubling;
size does not enter to first order since the contrast field vanishes on the ray. The mean
output is reset and, by permutation symmetry, the mean input does not affect centred sizes; the
coupling from contrast into size is bounded in the maximum norm uniformly in $k$, and a large
weight on the contrast block absorbs it. For (ii), scaled jumps are $O(1/M)$, scaled
intensities $O(M)$, and evaluating the mobility at an endpoint of each edge changes the scaled
drift by $O(1/M)$; the proofs of Propositions~\ref{app:prop:return} and~\ref{app:prop:lower}
then apply on the rescaled clock.
\end{proof}

\begin{proposition}[Bulk-exchange threshold]\label{app:prop:bulk}
Keep the mobility on all channels except exchange, let $g_0>0$ and $A=Jp-2h/p$. On the
equal-droplet fluid cycle, with count $m$ per slot and contrast $r>0$,
\begin{equation}\label{app:eq:bulk}
 (g_0+Jpr^2)\,\frac{d\log r}{d\log m}=A-2\ell\,m^\theta-Jpr^2 .
\end{equation}
Let $\Delta_0=A\log2-2\ell M^\theta(2^\theta-1)/\theta$. If $\Delta_0>0$ the doubling map from
$m=M$ to $2M$ has exactly one positive fixed contrast and attracts every positive contrast
monotonically; if $\Delta_0\le0$ every positive contrast decreases to zero. For $A>0$ the
polarized cycle thus exists and attracts exactly when
$M^\theta<A\theta\log2/\{2\ell(2^\theta-1)\}$.
\end{proposition}

\begin{proof}
Put $v=g_0\log r+Jpr^2/2$ (in this proof only $v$ is not a volume), so that
$dv=(A-2\ell m^\theta-Jpr^2)\,d\log m$ and $v$ changes over a doubling by
$\Delta_0-Jp\int_M^{2M}r^2\,d\log m$. Scalar solutions preserve order and $v$ increases with
$r$, so this displacement is strictly decreasing in the initial contrast; it tends to $\Delta_0$
as $r\downarrow0$ and is negative at $r=1$, where the field points inward.
\end{proof}

This is a threshold of the fluid cycle, a ceiling on the newborn count; it does not turn the
discrete falling-factorial corrections into an exact finite-count statement.

\section{Selection and encounters}\label{app:selection}

\begin{proposition}[Washout floor]\label{app:prop:washout}
Let $\tau$ be the first division time, infinite on death, $\mathcal R$ the event of two ready
sisters, and let an independent exponential clock of rate $\gamma>0$ remove the parent. A ready
living family has probability $\E[\ind_{\mathcal R}e^{-\gamma\tau}]$, which tends to
$e^{-\gamma t_w}<1$ if $\tau\to t_w>0$ in probability and $\Prob(\mathcal R)\to1$. At
$(h,\ell,p,b)=(3,\tfrac18,4,5)$ with $n_0=kM$, the first living division fails with probability
at least $(1-e^{-\gamma/98})(1-e^{-0.318147\,n_0})$.
\end{proposition}

\begin{proof}
Condition on the chemical path and integrate the clock; $e^{-\gamma t}$ is bounded and
continuous, with value zero at infinity. For the floor, the parent needs at least $n_0/2$ upward
events, each adding at most two molecules. Births have rate at most $10n_0$ and pair input at
most $3(2n_0+1)/4$, in total at most $(49/4)n_0$. A dominating Poisson variable at time $1/98$
has mean $n_0/8$, and the Chernoff bound with tilt $\log4$ gives
$\Prob(\tau\le1/98)\le\exp[-(\tfrac12\log4-\tfrac38)n_0]$ with exponent $0.318147\ldots$;
washout before $1/98$ is independent of this event.
\end{proof}

\begin{lemma}[Survival marks and the neutral control]\label{app:lem:marks}
\textup{(i)} Let each dividing parent of the neutral tree survive independently with probability
$s(w)$ depending on its word. For an ancestry event $\mathcal B$ of depth $T$ the expected number
of living descendants realizing it is $2^T\,\E_0[\ind_{\mathcal B}\prod_{j<T}s(W_j)]$, with
$\E_0$ for a uniform tag in the neutral process and $W_j$ the parental words; a faithful mission
has $s(w)^T$ times its neutral probability. \textup{(ii)} If two product laws on $\{0,1\}^m$ have
bit probabilities $\pi_i\le\pi_i'$ and $f(u)\le f'(u')$ whenever $u\le u'$ coordinatewise, then
the mean of $f$ under the first is at most that of $f'$ under the second.
\end{lemma}

\begin{proof}
(i) Give the parents independent uniform marks, sum the indicators over the $2^T$ tags and
condition on the neutral tree; exchangeability of sisters replaces the average over tags by one
uniform tag, with no independence between sisters. (ii) By induction it suffices to treat one
bit, with conditional means satisfying $\alpha_0\le\alpha_0'$, $\alpha_0\le\alpha_1'$,
$\alpha_1\le\alpha_1'$; then
$(1-\pi)\alpha_0+\pi\alpha_1\le(1-\pi)\alpha_0+\pi\alpha_1'\le(1-\pi')\alpha_0+\pi'\alpha_1'
\le(1-\pi')\alpha_0'+\pi'\alpha_1'$.
\end{proof}

By (ii), when the probabilities of favourable bits rise, the mean of every increasing score
rises without selection. By (i), with survival $s_0,s_1,s_2$ for words with no, one and two
favourable bits, the daughter histories $(0,0,0,0)$, $(1,1,1,1)$, $(1,2,2,2)$ of a founder of
word $0$ have multipliers $s_0^4$, $s_0s_1^3$, $s_0s_1s_2^2$.

\begin{proposition}[Growth and division order on perturbed rays]\label{app:prop:ray}
Multiply both directions of $F+X_i\rightleftharpoons2X_i$ by $1+e_i$, and let
$X_i=(P_i+S_i)/2$, $f_i=X_i(b-X_i)$. A stationary ray satisfies
\begin{equation}\label{app:eq:ray}
 F_i+e_if_i=gP_i,\qquad (b-2\ell-P_i-g)\,S_i+e_if_i=0,\qquad k^{-1}\textstyle\sum_iP_i=p .
\end{equation}
Fix $k$ and $a,\lambda>0$. \textup{(i)} For small $e$ each word $w$ has a unique, analytic,
stable ray near its polarized point, with growth rate
$g(w)=\lambda+k^{-1}\sum_ie_if_i/S_i$. \textup{(ii)} On a box of positive perturbations,
flipping slot $i$ from $-$ to $+$ raises $g$ by at least $c_ie_i/2$, where
$c_i=\{X_+(b-X_+)+X_-(b-X_-)\}/(ks)>0$, $X_\pm=(p\pm s)/2$. \textup{(iii)} There are newborn
neighbourhoods of the rays from which both sisters return with failure at most $CkTe^{-cM}$,
and from which a newborn of the faster of two words divides second with probability at most
$Cke^{-cM}$; the constants may depend on $k$, $e$ and the smallest gap.
\end{proposition}

\begin{proof}
(i) Eliminate $g=\overline{(F+ef)}/p$ and restrict the $P$ equations to zero mean. At $e=0$ the
derivative is the linearization in Proposition~\ref{app:prop:return}: eigenvalue $-2Js^2/p$ for
the mean contrast and the matrix $\mathbf A$, of negative trace and positive determinant, for
each centred pair. The analytic implicit function theorem gives the continuation, and stability
persists. Dividing the second equation by $S_i$ and averaging gives $g$. (ii) The linear term of
$g$ on $w$ is $\sum_ie_iw_iX_{w_i}(b-X_{w_i})/(ks)$. Let $\Delta_i(e)$ be the gain of the flip.
When $e_i=0$ slot $i$ is unperturbed, its reflection is a symmetry, and $\Delta_i=0$ whatever
the other perturbations. At $e=0$, $\partial\Delta_i/\partial e_i=c_i>0$ since $0<X_\pm<p<b$; by
continuity and finiteness of the set of words it is at least $c_i/2$ on a box, and integrating
in $e_i$ gives $\Delta_i\ge c_ie_i/2$ however unequal the perturbations. (iii) In the quadratic Lyapunov norm of the stable linearization a small newborn neighbourhood
contracts at a division; the fluid division time is continuous near $(\log2)/g$, so the radius
can separate the times of unequal words, and Lemmas~\ref{app:lem:conc}
and~\ref{app:lem:split} apply. Since death has positive probability the mean division time need
not be finite; the statement orders windows of high probability.
\end{proof}

\begin{proposition}[Two positions]\label{app:prop:ranks}
Run $K$ positions with independent clocks; at a division one sister replaces the parent and the
other the occupant of a uniform position, and on a self-target one fair sister is kept. For
$K=2$ the $j$th prospective division, in order of time, is the first cross-target replacement
with probability $2^{-j}$. If $\tau_f<\tau_s$ are the relaxed periods of two words, the faster
of two synchronized newborns fixes faithfully with probability at least $\tfrac58-O(e^{-cM})$;
if $\tau_f=0.98\,\tau_s$ and the slower resident has residual lifetime $0.05\,\tau_s$, with
probability at most $\tfrac38+o(1)$.
\end{proposition}

\begin{proof}
Sample the two self-renewing tagged paths independently up to the first cross-target event,
with a fair target coin at each prospective division. Given the clock paths, the favourable
word makes the first cross-target replacement with probability $\sum_j2^{-j}I_j$, $I_j$
indicating that event $j$ is its own. For synchronized newborns the first event is fast and the
second fast division, at $2\tau_f$, precedes the second slow one, at $2\tau_s$, except with
probability $O(e^{-cM})$ by Proposition~\ref{app:prop:ray}(iii); the fast word owns rank one and
a rank at most three, and $\tfrac12+\tfrac18=\tfrac58$. In the aged case the slow events at
$0.05,1.05,\dots$ and the fast ones at $0.98,1.96,\dots$ give the slow word ranks one and three,
leaving at most $1-\tfrac12-\tfrac18$. Lineage and faithful word fixation differ by a vanishing
error over a fixed number of events, and more than $j$ events occur with probability at most
$2^{-j}$.
\end{proof}

Synchronized neutral clocks give $\tfrac12$ by exchangeability.

\begin{proposition}[Uniform resident phase]\label{app:prop:series}
Let a newborn of period $\tau_f$ meet a resident of period $\tau_s$ with residual lifetime
uniform on $(0,\tau_s)$, and $\per=\tau_f/\tau_s$. As $M\to\infty$ its fixation probability is
\[
 \Pbar(\per)=\sum\nolimits_{m\ge1}2^{-m-\lfloor m\per\rfloor}\bigl(1-\tfrac12\{m\per\}\bigr).
\]
$\Pbar$ is continuous and strictly decreasing on $[0,\infty)$, with $\Pbar(0)=1$,
$\Pbar(\tfrac12)=\tfrac47$, $\Pbar(\tfrac35)=\tfrac{661}{1275}$, $\Pbar(\tfrac23)=\tfrac{15}{31}$,
$\Pbar(1)=\tfrac13$. Hence $\Pbar(\per)>\tfrac12$ exactly when $\per<\perstar$, for a unique
$\perstar\in(\tfrac35,\tfrac23)$; numerically $\perstar=0.63554221$.
\end{proposition}

\begin{proof}
In units of $\tau_s$ the resident divides at $U,U+1,\dots$ with $U$ uniform, so before the $m$th
newborn division, at time $m\per$, it has divided $\lfloor m\per\rfloor$ times, plus once if
$U<\{m\per\}$. By Proposition~\ref{app:prop:ranks} the $m$th newborn division has expected
weight $2^{-m}\phi(m\per)$, $\phi(x)=2^{-\lfloor x\rfloor}(1-\{x\}/2)$. For the count clocks,
truncate at $j$ events: for almost every phase these are distinct and
Lemma~\ref{app:lem:conc} gives the same order with probability tending to one; the neglected
weight is at most $2^{-j}$. The function $\phi$ is continuous, with value $2^{-n}$ from both
sides at an integer $n$, and affine with negative slope between integers; the series converges
uniformly. At $\per=n_1/n_2$ in lowest terms, blocks of $n_2$ newborn divisions have ratio
$2^{-(n_1+n_2)}$, so $\Pbar$ is the first block over $1-2^{-(n_1+n_2)}$: the block is
$\tfrac38+\tfrac18$ at $\per=\tfrac12$ and $\tfrac13+\tfrac5{48}+\tfrac1{32}$ at
$\per=\tfrac23$. The values at $\tfrac35,\tfrac23$ straddle $\tfrac12$, and bisection on $64$
terms, with omitted mass at most $2^{-64}$, gives the decimals.
\end{proof}

The uniform phase is a sampling assumption for an immigrant; a mutant arising at a division may
see another phase law.

\section{Template competition}\label{app:template}

One compositional newborn and one protected master template of length $k$ occupy two positions
and share a conserved stock, large enough never to be exhausted, in which every resident
molecule and every template symbol, also of an unfinished copy, weighs one unit;
$m_{\rm free}$ is the part not held. The template incorporates one free unit at a time, each
position correct with probability $s/(1+s)$ independently, and an attempt
ends after $k$ incorporations. A failed copy is recycled. A faithful copy, of probability
$q=\{s/(1+s)\}^k$, draws a uniform target: on a self-target one genome is
recycled, on a cross-target the displaced cell. Displaced cells and discarded sisters are
recycled in full. All rates carry a common activity $\alpha(m_{\rm free})>0$, the template
incorporates at rate $v_T\alpha(m_{\rm free})$, and $b$ is maintained by a work bath.

\begin{proposition}[Fixation formula]\label{app:prop:fix}
Every event conserves the stock, and in the operational time $du=\alpha(m_{\rm free})dt$ the two
founders evolve independently until the first cross-target event. Let $T_C$ be the operational
time of the first cross-target division of the self-renewing compositional path, infinite on
earlier death, $N_v$ an independent Poisson process of rate $v_T$, and
$\Natt=\lfloor N_v(T_C)/k\rfloor$. For $q>0$ the template wins with probability
\[
 \Psi(q)=1-\E\,(1-q/2)^{\Natt},\qquad (1-q/2)^{\infty}=0 ,
\]
which is continuous, and strictly increasing if $\Prob(0<\Natt<\infty)>0$. If
$\Psi(0+)<\tfrac12<\Psi(1)$ there is a unique $q_*$ with $\Psi(q_*)=\tfrac12$, and the template
is favoured exactly when $s>s_*=q_*^{1/k}/(1-q_*^{1/k})$; if $\Psi(1)\le\tfrac12$ no
specificity gives it a strict advantage.
\end{proposition}

\begin{proof}
Each event moves units between the free stock and one holding, and dividing the joint generator
by its common positive factor leaves the order of events unchanged and a sum of two uncoupled
generators. Given $\Natt$, each completed attempt is faithful and cross-targeted with
probability $q/2$ independently, and self-targeted copies change nothing; the template wins
exactly if some attempt succeeds, the mass at infinity being $\Prob(T_C=\infty)=\Psi(0+)$.
Continuity is dominated convergence, each $(1-q/2)^m$ with $1\le m<\infty$ decreases strictly,
and $q$ increases with $s$.
\end{proof}

\begin{proposition}[Evaluation at finite counts]\label{app:prop:resolvent}
Let $Q_C$ be the subgenerator of the compositional lineage on subthreshold states, killed at a
cross-target division, with the dead lineage kept as a state with zero row and each threshold
entrance integrated over the split and the target coin. With $R=v_T(v_TI-Q_C)^{-1}$ and $u=q/2$,
the template fixation probabilities, indexed by the compositional state, form the vector
$[I-(1-u)R^k]^{-1}\,u\,R^k\,\mathbf 1$.
\end{proposition}

\begin{proof}
$R=\int_0^\infty v_Te^{-v_Tt}e^{Q_Ct}dt$ is the substochastic transition matrix from one
incorporation to the next before killing. Conditioning on the first completed attempt, the
vector $\psi$ solves $\psi=uR^k\mathbf 1+(1-u)R^k\psi$, and $\|(1-u)R^k\|_\infty\le1-u<1$. A
kept sister that is already mature divides again at once; successive self-targets have
probability $\tfrac12$, so this reset kernel is a convergent geometric series.
\end{proof}

The component at the newborn is $\Psi(q)$, with no fitted waiting time.

For long templates start from a newborn at the centre of its growing ray. Its operational
division times concentrate at multiples of a period $\tau_C$
(Proposition~\ref{app:prop:return}) and each division is cross-targeted with probability
$\tfrac12$, so, truncating at finitely many divisions and then removing the truncation,
$T_C/\tau_C$ converges in law to $\Gamma$ with $\Prob(\Gamma=m)=2^{-m}$, $m\ge1$ (the geometric
cut law). With throughput $\nu=v_T\tau_C/k$, $N_v(T_C)$ is in the limit Poisson of mean
$k\nu\Gamma$, mixed over $\Gamma$; the same holds on the clock of
Proposition~\ref{app:prop:sub} at fixed $\nu$. In the rest of this appendix, and only here,
$z=1-q/2$; the limit $M\to\infty$ is taken first, at fixed $k$, and then $k\to\infty$ at fixed
$\nu$.

\begin{proposition}[Throughput laws]\label{app:prop:throughput}
\textup{(i)} For $k=1$, $\Psi=(1-\xi)/(1-\xi/2)$ with $\xi=e^{-q\nu/2}$, and the founders tie at
$q\nu=2\log(3/2)$. \textup{(ii)} As $k\to\infty$,
$1-\Psi_\infty(q)=\sum_{m\ge1}2^{-m}W_z(\nu m)$, where $W_z(x)=z^{\lfloor x\rfloor}$ off the
integers and $W_z(j)=(z^{j-1}+z^j)/2$ at an integer $j\ge1$. \textup{(iii)} For integer
$\nu=n\ge1$,
\[
 1-\Psi_\infty(q)=\frac{z^{n-1}(1+z)}{2\,(2-z^n)},
 \qquad\text{with a tie exactly when } 2z^n+z^{n-1}=2 .
\]
\textup{(iv)} With perfect copying $\Psi_\infty\le\tfrac13$ for $\nu<1$, $=\tfrac12$ at $\nu=1$,
and $\ge\tfrac23$ for $\nu>1$; at $\nu=1$ any imperfect copying leaves the compositional founder
ahead. \textup{(v)} For integer $n\ge2$ the tie equation has exactly one root
$z_*\in(\tfrac12,1)$, and $q_\infty=2(1-z_*)$: for $n=2$, $z_*=(\sqrt{17}-1)/4$ and
$q_\infty=0.43845$; for $n=4$, $q_\infty=0.21005$. Moreover $s_{*,k}/k\to1/(-\log q_\infty)$.
\end{proposition}

\begin{proof}
(i) Given $\Gamma=m$ the Poisson generating function gives $\E z^{\Natt}=e^{-\nu m(1-z)}=\xi^m$,
and $\sum_m2^{-m}\xi^m=\xi/(2-\xi)$. (ii) Given $\Gamma=m$ the Poisson variable over $k$
concentrates at $\nu m$; at an integer $j=\nu m$ its centred normal limit puts probability
$\tfrac12$ on either side of $kj$, and bounded convergence gives the series. (iii)
$W_z(nm)=z^{nm-1}(1+z)/2$ and $\sum_m(z^n/2)^m=z^n/(2-z^n)$. (iv) Here $z=\tfrac12$. For
$\nu<1$ the limiting number of attempts given $\Gamma=m$ is at most $m-1$, so
$1-\Psi_\infty\ge\sum_m2^{-m}2^{-(m-1)}=\tfrac23$; for $\nu>1$ it is at least $m$, so
$1-\Psi_\infty\le\sum_m4^{-m}=\tfrac13$; and (iii) with $n=1$ is $(1+z)/\{2(2-z)\}$, equal to
$\tfrac12$ at $z=\tfrac12$ and larger beyond. (v) $2z^n+z^{n-1}$ increases on $(0,1)$ from
below $2$ at $z=\tfrac12$ to $3$ at $z=1$. At a prescribed fidelity,
$q^{1/k}/(1-q^{1/k})=k/(-\log q)-\tfrac12+O(k^{-1})$, and convergence with monotonicity of the
finite-length roots gives the limit.
\end{proof}

Thus a strict long-template advantage is possible exactly when $\nu>1$.

\begin{proposition}[Finite-length correction]\label{app:prop:sqrtk}
For integer $n\ge2$, uniformly near $q_\infty$,
\[
 \Psi_k(q)=\Psi_\infty(q)+\frac1{\sqrt k}\sum_{m\ge1}
 \frac{2^{-m}(1-z)\,z^{nm-1}}{3\sqrt{2\pi nm}}+O(k^{-1}),
\]
so that $q_k=q_\infty-c_2/\sqrt k+O(k^{-1})$ with $c_2>0$, and the finite-length critical
specificity differs from $k/(-\log q_\infty)$ by a term of order $\sqrt k$.
\end{proposition}

\begin{proof}
The correction is the Poisson mass at the last symbol of a block. For an integer mean $\Lambda$,
integration by parts identifies the probability that a Poisson variable is at most $\Lambda-1$
with the upper tail, at its mean, of a gamma law of shape $\Lambda$. Substituting
$t=\Lambda+x\sqrt\Lambda$ and using Stirling's formula gives the normal density times
$1+(x^3/3-x)/\sqrt\Lambda$, with remainder at most $C(1+x^8)e^{-x^2/4}/\Lambda$ for
$0\le x\le\Lambda^{1/12}$ and a Chernoff bound beyond; integration gives
$\tfrac12-1/(3\sqrt{2\pi\Lambda})+O(1/\Lambda)$. With $\Lambda=knm$, given $\Gamma=m$ there are
$nm-1$ attempts with this probability and $nm$ otherwise, up to $O(\exp(-c_n\sqrt k))$ for
$m\le\sqrt k$; the geometric tail beyond is exponentially small. The coefficient and
$\Psi_\infty'(q_\infty)$ are positive, so the root moves as stated, and inverting the site
fidelity multiplies the displacement by a factor of order $k$.
\end{proof}

\section{Formal verification and declaration map}\label{app:formal}

The file \lean{Challenge.lean} states, in the namespace \lean{OriginOfLife}, the algebraic,
combinatorial, differential and series identities used above, and \lean{Solution.lean} proves
the identical statements in Lean~4 (v4.30.0) with Mathlib (v4.30.0), without \lean{sorry} and
with no axioms beyond \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. Exactly the
declarations listed below are machine-checked. The Markov process itself is not defined there;
the concentration and split estimates (Lemmas~\ref{app:lem:conc}, \ref{app:lem:split}) with the
stopping-time arguments built on them, the central limit steps (Lemma~\ref{app:lem:gauss},
Propositions~\ref{app:prop:throughput}, \ref{app:prop:sqrtk}), the changes of measure
(Propositions~\ref{app:prop:critical}, \ref{app:prop:erasure}) and the implicit-function
continuation (Proposition~\ref{app:prop:ray}) are proved conventionally in
Appendices~\ref{app:count} to~\ref{app:template}, as are $\Pbar(\tfrac12)$ and the decimals of
$\perstar$, which the formal statement places between $\tfrac35$ and $\tfrac23$.

\begin{center}\small\renewcommand{\arraystretch}{0.93}
\begin{tabular}{@{}cp{.50\linewidth}l@{}}
\toprule
Thm. & Mathematical step & Lean declaration\\
\midrule
1 & Every reaction conserves unit mass & \lean{unit\_mass\_conservation}\\
1 & Internal cycles are $(c+d,\,c-d,\,c,\,d)$ & \lean{internal\_cycles}\\
1 & Cycle affinity $2c\log b$ & \lean{cycle\_affinity\_law}\\
1 & Detailed balance, shared ensemble & \lean{shared\_detailed\_balance}\\
1 & Detailed balance, local ensembles, all $\theta$ and $e_i$ & \lean{local\_detailed\_balance}\\
1 & Circuit ratio $b^2V(n+1)/V(n)$ & \lean{fixed\_volume\_cycle\_defect}\\
1 & Tangent identity \eqref{app:eq:tangent} for $G$ & \lean{tangent\_concavity}\\
1 & $\prho>0$, $G(\prho,\rho)=0$, $G(q,\rho)\ge0\Leftrightarrow q\ge\prho$ & \lean{threshold\_concentration}\\
1 & Shared capacity $D\ge k\prho$ & \lean{shared\_capacity}\\
1 & Local capacity $q\ge\prho$ & \lean{local\_capacity}\\
1 & Washout time $\log(1/\rho)/[-G(D/k,\rho)]$ & \lean{washout\_time\_bound}\\
1 & Derivative of the Lyapunov function $V$ & \lean{single\_slot\_lyapunov}\\
1 & Positivity of $H(p+B)-b$ & \lean{lyapunov\_damping\_positive}\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small\renewcommand{\arraystretch}{0.93}
\begin{tabular}{@{}cp{.50\linewidth}l@{}}
\toprule
Thm. & Mathematical step & Lean declaration\\
\midrule
2 & Energy identity of Proposition~\ref{app:prop:global} & \lean{geometric\_mean\_dissipation}\\
2 & Reflection invariance gives the uniform word law & \lean{reflection\_invariant\_uniform}\\
2 & $\mathbf A^{\!\top}\mathbf Q+\mathbf Q\mathbf A=-4Lq^2I$, $\mathbf Q>0$ & \lean{centered\_mode\_lyapunov}\\
2 & Iteration: $cM\ge\log(CkT/\delta)$ suffices & \lean{mission\_copy\_budget}\\
2 & $2^n-1$ allotments leave a daughter nonempty & \lean{nonempty\_allocations}\\
2 & $\prod_i(1-2^{-n_i})\le\exp(-k2^{-2M-1/k})$ & \lean{slot\_survival\_bound}\\
2 & Lower bound on $2M$ & \lean{copy\_lower\_bound}\\
\midrule
3 & Solution $u^\theta=u_0^\theta+\theta\lambda t$ & \lean{sublinear\_growth\_law}\\
3 & Centred size multiplier $2^{-\theta}<1$ & \lean{sublinear\_share\_contraction}\\
3 & Contrast multiplier $2^{-2a/\lambda}<1$ & \lean{contrast\_multiplier}\\
3 & Triangular map contracts in a weighted maximum norm & \lean{triangular\_return\_contraction}\\
3 & Value and sign of $\Delta_0$ & \lean{bulk\_mirror\_threshold}\\
3 & Midpoint loss of the share potential $U$ & \lean{share\_cut\_loss}\\
3 & Restoration at most the positive variation & \lean{share\_restoration\_bound}\\
3 & Equal marginals; $2$ and $2^{m+1}+2$ failing allotments & \lean{marginal\_invisibility}\\
3 & Failure probabilities $2^{-(m+1)}$, $\tfrac12+2^{-(m+1)}$ & \lean{marginal\_invisibility\_gap}\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small\renewcommand{\arraystretch}{0.93}
\begin{tabular}{@{}cp{.50\linewidth}l@{}}
\toprule
Thm. & Mathematical step & Lean declaration\\
\midrule
4 & Growth identity $g=\lambda+k^{-1}\sum_ie_if_i/S_i$ & \lean{perturbed\_ray\_growth}\\
4 & Flip coefficient $c_i>0$ & \lean{flip\_coefficient\_pos}\\
4 & Flip gain at least $c_ie_i/2$ & \lean{flip\_gain}\\
4 & Neutral control, Lemma~\ref{app:lem:marks}(ii) & \lean{cube\_expected\_order}\\
4 & Synchronized newborn: at least $\tfrac58$ & \lean{synchronized\_newborn\_advantage}\\
4 & Aged resident: at most $\tfrac38$ & \lean{aged\_resident\_reversal}\\
4 & Convergence of the invasion series & \lean{invasion\_series\_summable}\\
4 & $\Pbar$ strictly decreasing & \lean{invasion\_strictAnti}\\
4 & $\Pbar$ continuous & \lean{invasion\_continuous}\\
4 & Values of $\Pbar$ at $0,\tfrac35,\tfrac23,1$ & \lean{invasion\_values}\\
4 & Threshold $\perstar\in(\tfrac35,\tfrac23)$ & \lean{invasion\_threshold}\\
\midrule
5 & Conservation of the stock & \lean{monomer\_conservation}\\
5 & $\Psi$ strictly increasing in $q$ & \lean{fixation\_strict\_mono}\\
5 & Inversion giving the critical specificity & \lean{critical\_specificity}\\
5 & Integer-throughput law & \lean{integer\_throughput\_law}\\
5 & Tie exactly on $2z^n+z^{n-1}=2$ & \lean{throughput\_tie\_polynomial}\\
5 & Cliff at $\nu=1$ with perfect copying & \lean{throughput\_one\_cliff}\\
5 & At $\nu=1$, imperfect copying loses & \lean{unit\_throughput\_no\_advantage}\\
5 & Unique root $z_*\in(\tfrac12,1)$ for $n\ge2$ & \lean{critical\_fidelity\_root}\\
5 & Root $(\sqrt{17}-1)/4$ at $n=2$ & \lean{throughput\_two\_root}\\
\bottomrule
\end{tabular}
\end{center}